\documentclass[11pt,letterpaper]{article}
\usepackage[margin=1.04in,top=1.02in,bottom=1.02in,headheight=23pt,headsep=15pt,footskip=25pt]{geometry}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage[sc]{mathpazo}
\usepackage[scaled=.93]{helvet}
\usepackage{microtype,graphicx,booktabs,enumitem,xcolor,titlesec,fancyhdr,caption}
\definecolor{ink}{HTML}{143A4C}
\definecolor{wave}{HTML}{066662}
\definecolor{rust}{HTML}{A34128}
\definecolor{dim}{HTML}{4D616B}
\usepackage[colorlinks=true,linkcolor=wave,citecolor=wave,urlcolor=wave,bookmarksnumbered=true]{hyperref}
\setlist{itemsep=2pt,topsep=3pt,leftmargin=2.2em}
\setlist[enumerate]{label=\textup{(\roman*)}}
\titleformat{\section}{\Large\bfseries\color{ink}}{\textcolor{rust}{\thesection}}{.65em}{}
\titlespacing*{\section}{0pt}{12pt plus 2pt}{5pt}
\newtheoremstyle{tidy}{7pt}{7pt}{\itshape}{}{\bfseries\color{ink}}{.}{.45em}{}
\theoremstyle{tidy}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}

\newtheorem{proposition}[theorem]{Proposition}

\newcommand{\R}{\mathbb R}
\newcommand{\T}{\mathsf T}

\newcommand{\abs}[1]{\lvert #1\rvert}
\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\lead}[1]{\par\noindent{\bfseries\color{ink}#1.}\enspace}
\DeclareCaptionLabelSeparator{gap}{.\enspace}
\renewcommand{\headrulewidth}{.35pt}
\renewcommand{\headrule}{\hbox to\headwidth{\color{wave}\leaders\hrule height \headrulewidth\hfill}}
\fancypagestyle{first}{\fancyhf{}\renewcommand{\headrulewidth}{0pt}\fancyfoot[R]{\small\color{dim}\thepage}}
\newcommand{\front}[2]{%
\thispagestyle{first}
\noindent{\sffamily\footnotesize\bfseries\color{wave}LEARNED RESPONSE LABS}\par
\vspace{6pt}\noindent{\color{ink}\fontsize{23.2}{28}\selectfont\bfseries #1\par}
\vspace{3pt}\noindent{\color{ink}\large #2\par}
\vspace{6pt}\noindent{\large Adam Guetz}\footnote{ORCID \href{https://orcid.org/0000-0003-0105-4628}{0000-0003-0105-4628}; \href{mailto:learnedresponselabs@gmail.com}{learnedresponselabs@gmail.com}. See ``A note on process'' for authorship and review status.}\hfill{\small\sffamily\color{dim}December 24, 2026}\par
\vspace{3pt}\noindent{\color{wave}\rule{\linewidth}{.65pt}}\par\vspace{4pt}}
\newcommand{\shorttitle}{Where can two particles hide?}
\hypersetup{pdftitle={Where can two particles hide?},pdfauthor={Adam Guetz}}

\pdftrailerid{}
\begin{document}
\front{Where can two particles hide?}{Hidden pairs and the one-loop amplituhedron}

\noindent A loop can be made by hiding. Take a scattering process without loops, let two of its
particles be neighbors, and forget these two. What is left of them is a line, the momentum that runs
in the loop. In the geometry of the amplituhedron this becomes a plain question: which points of the
one-loop amplituhedron come from a hidden pair? The pair may hide in one fixed gap between two visible
neighbors, or in any gap. \textbf{If all gaps are allowed, hidden pairs reach everything for $k=2$, and
for $k=3$ as soon as six particles are visible. For $k\ge4$ they always miss something. But the pair
never has to sit deeper than two steps behind a gap, and for $k\le7$ one step is enough.} Here $k$ is the
number of particles of negative helicity, and ``everything'' means everything up to a set of lower dimension.
The bounds on the steps rest on a theorem in a recent preprint of Tessler \cite{T}.

\begin{table}[ht]\centering\small
\begin{tabular}{@{}llllc@{}}\toprule
$k$ & visible particles & one gap reaches & all gaps together reach & steps needed\\\midrule
$2$ & every $n\ge4$ & everything & everything & $0$\\
$3$ & $n=5$ & only a part & only a part & $1$\\
$3$ & every $n\ge6$ & only a part & \textbf{everything} & $0$\\
$4,5,6,7$ & every $n\ge k+2$ & only a part & only a part & $1$\\
$8$ & $n=10$ & only a part & only a part & $2$\\
$8$ & every $n\ge11$ & only a part & only a part & $1$\\
$\ge9$ & every $n\ge k+2$ & only a part & only a part & $2$\\\bottomrule
\end{tabular}
\caption{What hidden pairs reach. The last column says how many steps behind a gap one must allow the
pair to sit so that everything is reached. For $k\ge9$ and $n\ge k+3$ we show that two steps are needed for an
open set of data $Z$ of the visible particles.}\label{tab:main}
\end{table}

For $k=3$ there is a picture. A point of the one-loop amplituhedron is given by a convex polygon whose
corners are the visible particles, and \textbf{the pair can hide behind a side exactly if the two angles
at this side add up to less than $180^\circ$} (Figure~\ref{fig:rooms}). In a regular hexagon they add up
to $240^\circ$, so no side has room. But many polygons give the same point. For six particles they are the
views of six fixed points in space from an eye that moves between them, and from some place a side
opens (Section~\ref{sec:eye}). For $k\ge4$ a ring with $k-1$ walls on it takes the place of the polygon
(Section~\ref{sec:walls}). The pair fits into a gap if all walls can stand close to this gap, and every wall
that stays away costs one step.

\begin{figure}[ht]
\centering
\includegraphics[width=.9\linewidth]{rooms.pdf}
\caption{The case $k=3$. Left: the two angles at the lower side add up to less than $180^\circ$, so
the neighboring sides, drawn further, move apart. The hidden particles $A$ and $B$ are points at infinity
between them. Right: in a regular hexagon the lines meet, and there is no room.}\label{fig:rooms}
\end{figure}

\section{Hiding a pair}\label{sec:hiding}

\lead{Flags} Let $k\ge2$ and $n\ge k+2$. A matrix is \emph{positive} if all its maximal minors are
positive, and \emph{nonnegative} if they are nonnegative and not all zero. We fix a positive
$(k+2)\times n$ matrix $Z$ with the columns $z_1,\dots,z_n$. They are the data of the $n$ visible
particles. A \emph{flag} is a pair of spaces $R\subset P\subset\R^n$ of dimensions $k-2$ and $k$. It is
positive, or nonnegative, if both spaces are row spaces of such matrices. The map $Z$ sends a row
$f$ to the vector $\sum_jf_jz_j$ in $\R^{k+2}$. The \emph{one-loop amplituhedron} is the set of the
images $Z(R)\subset Z(P)$ of all nonnegative flags, and these images have the dimensions $k-2$ and $k$
again \cite{AT}. In physics $Z(R)$ is called $Y$, and $Z(P)$ modulo $Y$ is the line of the loop. Our $k$
is larger by two than the one in \cite{AT}.

Positive flags are dense among the nonnegative ones: multiply $R$ and $P$ by a totally positive matrix
close to the identity. Their images are interior points of the one-loop amplituhedron, because $Z$ is
surjective. So up to lower dimension only positive flags matter.

\lead{The ring} The labels go around a ring. We continue the columns $C_j$ of a matrix with the row space
$P$ by $C_{j+n}=(-1)^{k-1}C_j$, and also $z_{j+n}=(-1)^{k-1}z_j$. With these signs all minors stay
positive for increasing labels among any $n$ successive ones. The \emph{gap} $g$ is the one between the
labels $g$ and $g+1$.

\lead{Hiding} Put two more particles $A,B$ into the gap $g$. This means a positive
$k\times(n+2)$ matrix with the columns $C_{g+1},\dots,C_{g+n},A,B$. Now hide them. Let $P$ be the row space
of the visible columns, and let $R\subset P$ come from the combinations of rows that vanish at $A$ and
$B$. The minors that contain neither or both of $A$ and $B$ show that $R\subset P$ is a positive flag.
We say that the pair \emph{fits into the gap} $g$ of a flag that arises in this way, and that the gap
\emph{reaches} its image.

\lead{Steps} A pair can also sit deeper. A \emph{bridge} at the gap $i$ adds a positive multiple of one of
the columns $C_i,C_{i+1}$ to the other. The flag stays positive. The pair sits \emph{$d$ steps behind the
gap $g$} of a flag if a sequence of bridges, exactly $d$ of them at the gap $g$, makes this flag from
one in which the pair fits into $g$. Let $D_g$ be the least such $d$. In the graphs that are used for
positive matrices \cite{P} a bridge is a new edge between two neighboring legs. An edge at the gap $g$
closes this gap in front of the pair. Edges at other gaps are not in the way.

\begin{theorem}[Where]\label{thm:where}
Let $Z$ be positive.
\begin{enumerate}
\item For $k=2$ every single gap reaches the whole one-loop amplituhedron, up to lower dimension.
\item For $k=3$ every single gap misses an open set. All gaps together reach everything, up to lower
dimension, exactly if $n\ge6$.
\item For $k\ge4$ all gaps together miss an open set.
\end{enumerate}
\end{theorem}

\begin{theorem}[How deep]\label{thm:deep}
Let $k\ge4$, and let $Z$ be positive.
\begin{enumerate}
\item The flags in which the pair is at most two steps behind some gap reach everything, up to lower dimension.
\item For $k\le7$, and for $k=8$ with $n\ge11$, one step is enough.
\item For $k\ge8$ and $n=k+2$ the flags with at most one step miss an open set. For $k\ge9$ and $n\ge k+3$ they do so
for all $Z$ in some nonempty open set.
\end{enumerate}
\end{theorem}

For $k=3$ there is never more than one step. For few particles it is enough to count turns (Section~\ref{sec:more}). In
general parts (i) and (ii) use a theorem of Tessler \cite[Theorem~8.2]{T}: the cells of the one-loop recursion cover the
one-loop amplituhedron. For $k\le6$ the proof of (ii) can be followed by hand. For $k=7$ and $k=8$ it is a list of cases that
a program has found. Part (iii) needs neither.

\lead{What is known} Arkani-Hamed and Trnka make loops by hiding pairs of neighbors, and they note that
some positive matrices cannot be obtained in this way \cite[Section~8]{AT}. This is about matrices. Here the
question is about their images under $Z$, and for $k=3$ and $n\ge6$ the answer changes. For $k=2$ the
one-loop integrand comes from a tree amplitude by removing one pair \cite[Section~7.1]{ABCCT}. The polygons
for $k=3$ are those of Bai, He and Lam \cite{BHL}, and the walls below are sign changes in the spirit of
\cite{ATT}. In the recursion for loops \cite{ABCCT,T} the pair is hidden at one fixed place, and
Appendix~\ref{app:rec} reads off that the pair then sits inside a label, at most one step behind the two gaps next to
it. Galashin \cite{G} describes a loop
by two vertices that share a face anywhere in a planar graph, and shows that the images of suitable graphs
tile the loop amplituhedron. In these terms Theorem~\ref{thm:where} says that for $k\ge4$ faces at the
boundary are not enough. The flags in which the pair fits into one given gap are the totally positive flags
in the sense of Lusztig, after the ring is cut open at this gap, while the one-loop amplituhedron is the
image of all flags with nonnegative Pl\"ucker coordinates \cite{BK,BKX}. Complete flags that are nonnegative
in rotated orders are studied in \cite{GGG}, and \cite{E} has tropical spaces of ranks $2$ and $4$ with no
space of rank $3$ between them. We did not find the two questions of this paper in the literature, but our
search was limited.

\section{An arrow that turns}\label{sec:arrow}

Write a positive flag as a $k\times n$ matrix with the columns $C_1,\dots,C_n$, whose rows span $P$ and
whose first $k-2$ rows span $R$. Let $\sigma,\tau$ be the last two basis vectors of $\R^k$ and $\ell$ the
plane that they span. A bracket $(a_1\dots a_k)$ is the determinant of the columns with these labels, and
we also put other vectors into brackets. So the minors of $R$ are $(a_1\dots a_{k-2}\,\sigma\tau)$. We
choose the signs of the rows so that both kinds of minors are positive for increasing labels.

If a pair $A,B$ is hidden, the first $k-2$ rows vanish at $A$ and $B$, so both lie in $\ell$. One vector is
enough for the test:
\begin{equation}\label{eq:fits}
\begin{gathered}
\text{\emph{the pair fits into the gap $g$ exactly if some $X\in\ell$ has $(a_1\dots a_{k-1}X)>0$}}\\
\text{\emph{for all labels $g<a_1<\dots<a_{k-1}\le g+n$.}}
\end{gathered}
\end{equation}
For a hidden pair take $X=A$. Conversely let $X$ be such a vector. Two vectors $A,B\in\ell$ close to $X$, one on
each side of it and in the right order, have the same property, and $(a_1\dots a_{k-2}AB)>0$.

\lead{The arrow} For $X=x\sigma+y\tau$ let $\alpha_e(X)=(e{+}1\,\dots\,e{+}k{-}1\;X)$. This is a linear function $ux+vy$,
and we draw it as the arrow $(u,v)$. Its sign says on which side of a line $X$ lies. The step from $\alpha_e$ to $\alpha_{e+1}$ is called the
\emph{place} $e$. Because $\alpha_{e+n}=(-1)^{k-1}\alpha_e$, there are $n$ places on a ring. For a gap $g$ the
$n-k+1$ places $g,g+1,\dots,g+n-k$ are \emph{outside}, and the other $k-1$ places $g-k+1,\dots,g-1$ are the
\emph{stretch} of the gap. For $k=4$, $n=6$ and the gap $1$ the places $1,2,3$ are outside, and $4,5,6$ are the stretch.

\lead{The symmetric flag} For an integer $m$ let $u_m$ be the row with the entries $e^{i\pi mj/n}$, $j=1,\dots,n$.
The rows $u_m$ with $m=k-1,k-3,\dots,-(k-1)$ span the complex version of a real space $P$, and those with
$\abs m\le k-3$ of a real space $R$. By Vandermonde's determinant their minors are, up to a common factor, the
products of $\sin(\pi(b-a)/n)$ over all pairs $a<b$ of their labels. So this flag is positive. The same
computation with $u_{k-1}$ and the rows with $\abs m\le k-3$ shows that, in suitable coordinates,
\begin{equation}\label{eq:sym}
\text{\emph{the arrow $X\mapsto(a_1\dots a_{k-1}X)$ points in the direction $(a_1+\dots+a_{k-1})\,\pi/n$.}}
\end{equation}
At the place $e$ the label $e+1$ is replaced by $e+k$. So for this flag every place is a turn by $(k-1)\pi/n$.

\begin{lemma}\label{lem:turn}
For every positive flag the arrow turns at every place to the same side by less than a half turn, and once around
the ring it makes $k-1$ half turns.
\end{lemma}

\begin{proof}
The first claim is a Pl\"ucker relation:
\[
\alpha_e(\sigma)\,\alpha_{e+1}(\tau)-\alpha_e(\tau)\,\alpha_{e+1}(\sigma)
=(e{+}1\dots e{+}k)\,(e{+}2\dots e{+}k{-}1\;\sigma\tau)>0 .
\]
The whole turn is a multiple of a half turn. So it does not change while the flag moves and stays positive. Let
$T$ be the cyclic shift of $\R^n$ with the sign $(-1)^{k-1}$ at the end. This is the right sign for the dimension
$k$ and also for $k-2$. By \cite{GKL} the maps $\exp(t(T+T^{\T}))$, $t\ge0$, keep $P$ and $R$ positive and move
them to the symmetric flag as $t\to\infty$. There the whole turn is $n\cdot(k-1)\pi/n$ by \eqref{eq:sym}.
\end{proof}

Let $U_g$ be the turn outside, from $\alpha_g$ to $\alpha_{g+n-k+1}$.

\begin{lemma}\label{lem:fits}
The pair fits into the gap $g$ exactly if $U_g<\pi$.
\end{lemma}

\begin{proof}
The values $\alpha_g(X),\dots,\alpha_{g+n-k+1}(X)$ are the brackets of \eqref{eq:fits} with successive labels. If
they are positive, so are all brackets of \eqref{eq:fits}, by induction on $a_{k-1}-a_1$. Indeed let the labels
not be successive, $p$ the first and $q$ the last of them, $U$ the others, and $b$ a label between $p$ and $q$
that is missing. Take $X'\in\ell$ so that $X,X'$ is oriented like $\sigma,\tau$. Then
\[
(p\,U\,q\,X)\,(U\,b\;XX')=(p\,U\,b\,X)\,(U\,q\;XX')+(U\,b\,q\,X)\,(p\,U\;XX') ,
\]
with the labels of each bracket in increasing order. The brackets with $XX'$ are minors of $R$, and the other two
on the right are positive by induction. So the pair fits exactly if some $X$ makes the arrows from $\alpha_g$ to
$\alpha_{g+n-k+1}$ positive. They turn to one side in steps of less than $\pi$ and by $U_g$ in all, so such an $X$
exists exactly if $U_g<\pi$.
\end{proof}

\lead{Two simple cases} For $k=2$ the whole turn is $\pi$, and one place is not outside. So $U_g<\pi$ for every
gap of every positive flag. This is part (i) of Theorem~\ref{thm:where}. For $n=k+2$ the matrix $Z$ is
invertible, and every point of the one-loop amplituhedron comes from one flag only. Three places are outside. For
the symmetric flag they turn the arrow by
\begin{equation}\label{eq:symU}
U_g=\frac{3(k-1)}{k+2}\,\pi ,
\end{equation}
which is more than $\pi$ for $k\ge3$. So for $n=k+2$ and $k\ge3$ all gaps together miss the image of this flag and
the points near it.

\lead{The polygon} Let $k=3$ and write $C_j=r_j\,(1,x_j,y_j)$ with $r_j>0$. The flag is positive exactly if the points
$p_j=(x_j,y_j)$ are the corners of a convex polygon, in counterclockwise order. The vectors in $\ell$ are points at
infinity. Because $(a\,b\,X)=r_ar_b\det(p_b-p_a,X)$, the arrow $\alpha_e$ is, up to a positive factor, the side from
$p_{e+1}$ to $p_{e+2}$ turned by a right angle, and the place $e$ is the exterior angle at $p_{e+2}$. So $U_g$ is the sum of all exterior
angles except those at $p_g$ and $p_{g+1}$. This is the sum of the two interior angles at $p_g$ and $p_{g+1}$, and
Lemma~\ref{lem:fits} becomes the rule of Figure~\ref{fig:rooms}.

\section{Six points and an eye}\label{sec:eye}

In this section $k=3$ and all gaps are allowed. We show that six visible particles are enough to reach
everything. Appendix~\ref{app:six} reduces larger $n$ to this case. Together with the last section
this gives the second half of Theorem~\ref{thm:where}(ii).

\lead{Limits} Call a nonnegative flag \emph{open} at the gap $g$ if it is a limit of flags in which the pair
fits into $g$. The images of the flags that are open at some gap form a compact set. It is the closure of what
the gaps reach, and since all sets are semialgebraic, taking the closure adds only lower dimension. The flags whose
image lies in this compact set form a closed set. So it is enough to show the following for a dense set of
flags:
\begin{equation}\label{eq:goal}
\text{\emph{the flag has the same image as some flag that is open at some gap.}}
\end{equation}
By \eqref{eq:fits} a flag is open at $g$ exactly if some $X\ne0$ in $\ell$ has $(a_1\dots a_{k-1}X)\ge0$ for all
labels $g<a_1<\dots<a_{k-1}\le g+n$. (If there is such an $X$, multiply the columns in this order by a totally
positive matrix close to the identity.)

\lead{Three rules} For a nonnegative flag with $k=3$ the points $p_j$ run around a convex polygon. Several labels can
share a point, and a point can be \emph{flat}, that is, inside a side. If $r_j=0$ and $C_j\ne0$, the point is at
infinity. A zero column is no condition. We leave it out, so $p_g$ and $p_{g+1}$ are the nearest points on the two sides of
the gap $g$.
\begin{enumerate}[label=\textup{(\alph*)}]
\item \emph{A side.} Let all points be finite and $p_g\ne p_{g+1}$. The flag is open at $g$ exactly if the angles at
$p_g$ and $p_{g+1}$ add up to at most $\pi$. For the steps on the way from $p_{g+1}$ around the polygon to $p_g$ turn
by the sum of these angles, and an $X$ as above exists exactly if they lie in a closed half plane.
\item \emph{Infinity.} If $p_j$ is at infinity, the flag is open at both gaps next to $j$. Take $X=C_j$.
\item \emph{Quadrilaterals.} If the polygon is a quadrilateral and two opposite sides contain no flat point, the flag
is open at one of these two sides, because the four angles add up to $2\pi$.
\end{enumerate}

\begin{figure}[ht]
\centering
\includegraphics[width=.86\linewidth]{eye.pdf}
\caption{Six fixed points, three above the eye and three below. The lines through the eye meet the floor in the
corners of a hexagon. If the eye moves, the hexagon changes, but the point of the one-loop amplituhedron stays the
same. From this place one side is open.}\label{fig:eye}
\end{figure}

\lead{The eye} Let $n=6$. The six vectors $z_j$ in $\R^5$ satisfy one linear relation $\sum_j\kappa_jz_j=0$, and its
coefficients alternate in sign, say $\kappa_j>0$ for odd $j$. So the matrices with the same image as $(C_j)$ are,
up to a change of basis, the matrices with the columns
\[
C_j-\kappa_jw=\kappa_j\,(v_j-w),\qquad v_j=C_j/\kappa_j,\quad w\in\R^3 .
\]
This is a picture in space, with the first coordinate as height. Three fixed points $v_1,v_3,v_5$ lie above, three
points $v_2,v_4,v_6$ lie below, and the \emph{eye} $w$ is at a height between them. The corner $p_j$ of the
hexagon is the direction of the line from the eye to $v_j$. \textbf{So the hexagons for one point of the one-loop
amplituhedron are the views of the same six points from different places} (Figure~\ref{fig:eye}).

\begin{proof}[Proof of \eqref{eq:goal} for $n=6$]
Let $W$ be the set of all $w$ for which the weights, that is, the entries of the first row, and the $3\times3$ minors
of the matrix $(C_j-\kappa_jw)$ are nonnegative. The image is the same for all $w$, so neither the weights nor the minors all vanish, and
every $w$ in $W$ gives a nonnegative flag.

\emph{$W$ is a bounded convex polytope.} The weights and the minors are affine functions of $w$. If $W$ contained a half line, the spaces $P$ would tend along it to a nonnegative space of
dimension three that contains $\kappa$. A vector in such a space changes its sign at most twice \cite{K}, but
$\kappa$ does so five times.

\emph{Generic flags.} We may start with a positive flag for which no four of the $v_j$ lie in a plane and no two
have the same height. Then $w=0$ is an interior point of $W$.

\emph{Facets.} A nonnegative $P$ whose six minors with three successive labels are not zero is positive, because its
Grassmann necklace \cite{P} is that of the top cell. So every facet lies in the horizontal plane through some $v_j$ or
in a plane $H_a$ through $v_{a-1},v_a,v_{a+1}$. In the first case $p_j$ is at infinity for a general $w$ on the facet, and
rule (b) finishes the proof. So let all facets lie in planes $H_a$.

\emph{Vertices.} The planes $H_a$ and $H_{a+1}$ meet in the line $v_av_{a+1}$, and $H_{a-1},H_a,H_{a+1}$ meet only
in $v_a$. So no four of these planes have a common point: either three of them are successive, and their common point
is not on the fourth, or they form two pairs with the lines $v_av_{a+1}$ and $v_{a+3}v_{a+4}$, which do
not meet. Hence every vertex $w$ of $W$ lies on exactly three of the planes. If it has the height of some $v_j\ne w$,
rule (b) finishes the proof. Otherwise it is of one of these types.

\begin{center}\small
\begin{tabular}{@{}ll@{}}\toprule
planes $H$ & the view from $w$\\\midrule
$a,\,a{+}1,\,a{+}2$ & none, $w=v_{a+1}$\\
$1,3,5$ or $2,4,6$ & a triangle with a flat point on every side\\
$a,\,a{+}1,\,a{+}3$ & a quadrilateral with the corners $p_a=p_{a+1},\ p_{a+2},\ p_{a+4},\ p_{a+5}$, and $p_{a+3}$ is flat\\
$a,\,a{+}1,\,a{+}4$ & a quadrilateral with the corners $p_a=p_{a+1},\ p_{a+2},\ p_{a+3},\ p_{a+5}$, and $p_{a+4}$ is flat\\\bottomrule
\end{tabular}
\end{center}

In the last two rows $p_a=p_{a+1}$ is a true corner. Otherwise $w$ would lie in the plane through
$v_{a-1},v_a,v_{a+2}$, which meets the line $v_av_{a+1}$ only in $v_a$. The other corners are true because their
minors are not zero. By rule (c) a quadrilateral is open at some gap.

\emph{A quadrilateral occurs.} In the first type $w$ is the lowest of the three upper points or the highest of the
three lower ones. So this type occurs at most twice, and so does the second one. If there were no others, $W$ would
have at most four vertices. It has interior points, so it would be a tetrahedron, with one vertex on $H_1,H_3,H_5$
and one on $H_2,H_4,H_6$. But two vertices of a tetrahedron lie on two common facets.
\end{proof}

\section{What is missed}\label{sec:missed}

\lead{A test in the image} Let $e$ be a label and $b,b+1$ two neighbors with $e<b$ and $b+1<e+n$. For $X\in\ell$ let
\begin{equation}\label{eq:F}
F_{e,b}(X)=\sum_I\zeta_I\,(I\,X) ,
\end{equation}
where $I$ runs through the sets of $k-1$ labels among $e+1,\dots,e+n-1$ without $b$ and $b+1$, and $\zeta_I>0$ is the
minor of $Z$ with the labels $I$, $b$, $b+1$ and $e+n$.

\begin{lemma}\label{lem:test}
If the pair fits into the gap $g$, some $X\in\ell$ makes all $F_{g,b}(X)$ and all $F_{g+1,b}(X)$ positive. The
functions $F_{e,b}$ depend only on the image of the flag, up to a common factor and the coordinates in $\ell$.
\end{lemma}

\begin{proof}
In both cases the labels in $I$ lie between $g+1$ and $g+n$. So the $X$ of \eqref{eq:fits} makes every term
positive. For the second claim let $\rho,\rho'$ be the last two rows of the matrix. For $X=x\sigma+y\tau$ the brackets
$(I\,X)$ are the minors of the first $k-2$ rows together with the row $s_X=y\rho-x\rho'$. By Cauchy--Binet
$(-1)^{k-1}F_{e,b}(X)$ is the determinant of the images of these $k-1$ rows and of $z_e,z_b,z_{b+1}$.
\end{proof}

Call the gap $g$ of a nonnegative flag \emph{blocked} if no $X\ne0$ makes all $F_{g,b}(X)$ and $F_{g+1,b}(X)$
nonnegative. By Lemma~\ref{lem:test} the image alone then rules out this gap, whatever flag we choose for it. Call the label $e$
blocked if no $X\ne0$ makes all $F_{e,b}(X)$ nonnegative. Then both gaps next to $e$
are blocked. This does not change if the image moves a little. So
\begin{equation}\label{eq:blocked}
\text{\emph{gaps that are blocked for the same nonnegative flag together miss an open set.}}
\end{equation}

\lead{One gap for $k=3$} For $n=5$ we have seen that all gaps together miss an open set. Let $n\ge6$. By symmetry it is
enough to look at the gap between the labels $n$ and $1$. Take a convex quadrilateral with the corners
$p_1,p_3,p_4,p_n$ whose angles at $p_n$ and $p_1$ add up to more than $\pi$, and put zero columns at the other labels. In
each of four of the sums \eqref{eq:F} only one term is left: the sums for the label $n$ and the pairs $4,5$ and $2,3$
are positive multiples of $(1\,3\,X)$ and $(1\,4\,X)$, and those for the label $1$ and the same pairs are positive multiples of
$(3\,n\,X)$ and $(4\,n\,X)$. These arrows are the lines $p_1p_3$, $p_1p_4$, $p_3p_n$, $p_4p_n$, turned by a right angle. In this order they turn to one side,
in all by the exterior angles at $p_3$ and $p_4$, that is, by the sum of the angles at $p_n$ and $p_1$. This is more than
$\pi$. So no $X\ne0$ makes all four nonnegative, and the gap is blocked. This is the first half of
Theorem~\ref{thm:where}(ii).

\lead{All gaps for $k\ge4$} First let $n=k+2$. There are $k+1$ labels between $e$ and $e+n$, so each sum \eqref{eq:F}
has one term, and $I$ consists of the labels other than $b,b+1$. When $b$ goes down from $e+k$ to $e+1$, one label of
$I$ goes up by two at each step, and the arrow turns by less than $\pi$ to the same side as before. It starts at
$\alpha_e$ and ends at $\alpha_{e+2}$. So the label $e$ is blocked exactly if these steps add up to more than $\pi$. The arrows
$\alpha_g,\dots,\alpha_{g+3}$ are among the functions of the gap $g$, so this gap is blocked if $U_g>\pi$.

\emph{$k\ge5$.} For the symmetric flag the functions of a label turn by $2(k-1)\pi/(k+2)>\pi$, by \eqref{eq:sym}. So all
labels are blocked.

\emph{$k=4$.} The symmetric flag gives exactly a half turn. Take instead the flag of the matrix
\begin{equation}\label{eq:example}
\begin{pmatrix}2&2&1&0&-1&-2\\0&1&2&2&2&1\\1&0&-1&0&1&0\\0&1&0&-1&0&1\end{pmatrix} .
\end{equation}
All minors of $P$ and $R$ are positive. The arrows, written as their values at $\sigma$ and $\tau$, are
\[
\alpha_1,\dots,\alpha_6=(1,4),\ (-4,0),\ (1,-4),\ (4,-1),\ (0,4),\ (-4,-1) .
\]
They turn by about $104^\circ,104^\circ,62^\circ,104^\circ,104^\circ,62^\circ$. So $U_g=270^\circ$ for every $g$, and all gaps are
blocked. The functions of the label $1$ are $(1,4),(-8,4),(-8,-4),(1,-4)$. They turn by $208^\circ$, so this label is
blocked too.

Now let $n>k+2$. Take one of these flags on $k+2$ labels and number the labels so that $k+1$ is blocked. Let $c_1,\dots,c_{k+2}$ be
its columns. For small $t>0$ consider the flag with the columns $C_j=c_j$ for $j\le k$, $C_{k+1}=t\,c_{k+1}$, $C_n=c_{k+2}$ and
zero columns at the other labels. In the basis $z_1,\dots,z_k,\,tz_{k+1},\,z_n$ of $\R^{k+2}$ its image is that of the small flag. For
$k+1<j<n$ the coefficient of $z_j$ at $z_{k+1}$ is a quotient of two minors of $Z$, and positive. So in this basis $z_j$ tends, up to a
positive factor, to the basis vector number $k+1$ as $t\to0$: \emph{all labels from $k+1$ to $n-1$ bunch together at the blocked label.}

Up to positive factors, the functions of a label in the bunch tend to those of the blocked label, or to zero. The functions of
the other labels tend to their functions in the small flag, or to zero. Every function of the small flag occurs as a limit, and
additional functions cannot remove a block. So for small $t$ every label in the bunch is blocked, and with it every gap that
touches the bunch. The other gaps are blocked as in the small flag. Hence all gaps are blocked, and \eqref{eq:blocked} gives Theorem~\ref{thm:where}(iii).

\section{Walls on a ring}\label{sec:walls}

For larger $k$ the pair often does not fit. How much is in its way? Call $X\in\ell$ generic if no $\alpha_e(X)$ is
zero. The place $e$ is a \emph{wall} of $X$ if $\alpha_e(X)$ and $\alpha_{e+1}(X)$ have different signs. By
Lemma~\ref{lem:turn} every generic $X$ has exactly $k-1$ walls, one for each half turn of the arrow. By
Lemma~\ref{lem:fits} and its proof, \textbf{the pair fits into a gap exactly if some $X$ has all its walls in the stretch of
this gap.}

\begin{lemma}[A bridge moves a wall]\label{lem:bridge}
Let $k\ge3$, and let $X$ be generic before and after a bridge at the gap $i$ that adds a multiple of $C_i$ to $C_{i+1}$. Then the walls
of $X$ stay, or one wall moves from the place $i-1$ to $i$. Conversely let $X$ have a wall at $i$ and none at $i-1$. Then
there are $t>0$ such that $C_{i+1}-tC_i$ in the place of $C_{i+1}$ gives a positive flag, and for this flag $X$ has the wall
at $i-1$ instead of $i$. The mirror image holds too: if a multiple of $C_{i+1}$ is added to $C_i$, a wall can move
from $i-k+1$ to $i-k$, and this can be undone.
\end{lemma}

\begin{proof}
Write $0,1$ for the labels $i,i+1$, and
$U=\{i{+}2,\dots,i{+}k{-}1\}$, $U'=U\setminus\{i{+}k{-}1\}$, $f=i+k$. Of all arrows only
$\alpha_i(X)=(1\,U\,X)$ changes, to $(1\,U\,X)+t\,(0\,U\,X)$, or in the converse to $(1\,U\,X)-t\,(0\,U\,X)$. So only the places
$i-1$ and $i$ can change, and the number of walls stays $k-1$. We use two Pl\"ucker relations:
\begin{align}
(1\,U'\sigma\tau)(0\,U\,X)-(1\,U\,X)(0\,U'\sigma\tau)&=\alpha_{i-1}(X)\,(U\,\sigma\tau),\label{eq:one}\\
(1\,U\,f)(0\,U\,X)-(1\,U\,X)(0\,U\,f)&=-(0\,1\,U)\,\alpha_{i+1}(X).\label{eq:two}
\end{align}
Let $X$ have a wall at $i$ and none at $i-1$, and choose its sign so that $\alpha_{i-1}(X),\alpha_i(X)>0>\alpha_{i+1}(X)$. By
\eqref{eq:one} $(0\,U\,X)>0$. So adding a multiple of $C_i$ does not change the sign of $\alpha_i(X)$, and no wall moves from
$i$ to $i-1$. This is the first claim.

For the converse, $\alpha_i(X)$ becomes negative as soon as $t>t_X=(1\,U\,X)/(0\,U\,X)$. The minors of $P$ stay positive as long as
$t<t_P=(1\,U\,f)/(0\,U\,f)$, because the quotient $(1\,J)/(0\,J)$ is least when the labels $J$ are as small as possible, again by a
Pl\"ucker relation. In the same way those of $R$ stay positive as long as $t<t_R=(1\,U'\sigma\tau)/(0\,U'\sigma\tau)$. By
\eqref{eq:one} and \eqref{eq:two}, $t_X<t_R$ and $t_X<t_P$.
\end{proof}

\begin{theorem}[Steps are half turns]\label{thm:steps}
For every positive flag and every gap $D_g=\lfloor U_g/\pi\rfloor$. In particular $D_g\le k-2$ and $D_g\le n-k$.
\end{theorem}

\begin{proof}
For $k=2$ the pair fits into every gap, and both sides are zero. Let $k\ge3$. A generic $X$ has $\lfloor U_g/\pi\rfloor$ walls outside or
one more, and some $X$ has exactly $\lfloor U_g/\pi\rfloor$.

\emph{Not fewer steps.} Start with the pair in the gap and with an $X$ that has all its walls in the stretch. Keep this $X$
during the bridges, after a small change if necessary. By Lemma~\ref{lem:bridge} a wall can leave the stretch only by a bridge
at the gap $g$, from $g-1$ to $g$ or from $g-k+1$ to $g-k$, and each such bridge lets out at most one. So after $d$ of
them at most $d$ walls are outside, and $\lfloor U_g/\pi\rfloor\le d$.

\emph{Not more steps.} Take an $X$ with exactly $\lfloor U_g/\pi\rfloor$ walls outside. Number its walls $x_1<\dots<x_{k-1}$ among the
places $g-k+1,\dots,g-k+n$. Then $x_j\ge g-k+j$. By Lemma~\ref{lem:bridge} we can undo bridges so that $x_1$ goes down to $g-k+1$,
then $x_2$ to $g-k+2$, and so on. The next place is always free. A bridge at the gap $g$ is undone only when a wall
goes from $g$ to $g-1$, so once for each wall outside. In the end all walls are in the stretch, and the pair fits.

The bounds hold because the whole turn is $(k-1)\pi$, and because $n-k+1$ places are outside.
\end{proof}

The next result says that nothing else restricts the arrow.

\begin{proposition}[Every ring occurs]\label{prop:rings}
Let $\theta_e$, $e\in\mathbb Z$, be angles with $0<\theta_{e+1}-\theta_e<\pi$ and $\theta_{e+n}=\theta_e+(k-1)\pi$. Then there is
a positive flag whose arrows $\alpha_e$ point in the directions $\theta_e$.
\end{proposition}

\begin{proof}
For $k=2$ the arrow $\alpha_e$ is $C_{e+1}$ turned by a right angle, and the columns are free. Let $k\ge3$, and let $C_{i+1}$ lose $tC_i$ as in Lemma~\ref{lem:bridge}. Only
$\alpha_i$ changes, to $\alpha_i-t\beta$ with $\beta(X)=(0\,U\,X)$. By \eqref{eq:one} and \eqref{eq:two} the arrows
$\alpha_i-t_R\beta$ and $\alpha_i-t_P\beta$ are positive multiples of $-\alpha_{i-1}$ and of $\alpha_{i+1}$. So $\alpha_i$ turns
forward as $t$ grows, and the flag stays positive as long as $\alpha_i$ is less than a half turn away from $\alpha_{i-1}$ and has
not reached $\alpha_{i+1}$. By the mirror image it can turn backward in the same way. So every arrow can turn alone to every
direction that the conditions allow. The sequences $\theta$ with these conditions form an open convex set, and any two of
them are joined by finitely many moves of one angle at a time. Start with the symmetric flag.
\end{proof}

\lead{The smallest case} Let $k=4$ and $n=6$. The matrix $Z$ is invertible, so the images are the flags themselves.

\begin{proposition}\label{prop:small}
Let $k=4$ and $n=6$.
\begin{enumerate}
\item In every positive flag at least four of the six gaps have $D_g\le1$. If there are others, they are one gap or two
neighbors, with $D_g=2$.
\item Up to lower dimension, a flag in which the pair fits into no gap has the pair exactly one step behind each of the six gaps.
\item Up to lower dimension, one bridge in all is enough. There is an odd label $e$ such that the pair fits into one of the two gaps
next to $e$ after a multiple $t\ge0$ of the other label at this gap is taken from $C_e$. There is an even label of this
kind too.
\end{enumerate}
\end{proposition}

\begin{proof}
The outside of the gap $g$ consists of the places $g,g+1,g+2$, and its stretch is the outside of the opposite gap $g+3$. The whole
turn is $3\pi$, so $U_g+U_{g+3}=3\pi$.

(i) Let $U_g\ge2\pi$. Then $U_{g+3}\le\pi$. If also $U_{g+2}\ge2\pi$, the five places $g,\dots,g+4$ turn by more than $3\pi$,
because both sums count the place $g+2$, which turns by less than $\pi$. This is impossible, and the same holds for $g-2$.

(ii) If all $U_g\ge\pi$, then all $U_g\le2\pi$, and up to lower dimension none is equal to $2\pi$.

(iii) The pairs of places $e,e+1$ with odd $e$ divide the ring. So for one odd $e$ the arrow turns there by at most $\pi$, and up
to lower dimension by less. Take an $X$ without a wall at these two places. Its three walls are at three of the places
$e+2,\dots,e+5$. The stretch of the gap $e$ is $e+3,e+4,e+5$, and that of the gap $e-1$ is $e+2,e+3,e+4$.
\begin{center}\small
\begin{tabular}{@{}lll@{}}\toprule
free place & the pair & what is undone\\\midrule
$e+2$ & fits into the gap $e$ & nothing\\
$e+5$ & fits into the gap $e-1$ & nothing\\
$e+3$ & one step behind the gap $e$ & $C_e$ loses a multiple of $C_{e+1}$, the wall at $e+2$ moves to $e+3$\\
$e+4$ & one step behind the gap $e-1$ & $C_e$ loses a multiple of $C_{e-1}$, the wall at $e+5$ moves to $e+4$\\\bottomrule
\end{tabular}
\end{center}
With even $e$ it works in the same way.
\end{proof}

\begin{figure}[ht]
\centering
\includegraphics[width=.93\linewidth]{walls.pdf}
\caption{The flag \eqref{eq:example} as a ring with six particles and three walls. The walls stand $120^\circ$ apart and turn
together. The pair fits into the gap $(3,4)$ if all three stand in the shaded stretch. Left: at least one wall stays
outside. Right: after $\frac58$ of column 4 is taken from column 3, particle 2 stands further back, and the three walls
fit.}\label{fig:walls}
\end{figure}

\lead{A drawing to scale} For $k=4$ and $n=6$ the arrow turns by $3\pi$ on its way around the ring. Take two thirds of all angles,
and put the particle $h$ on a circle in the direction of $\alpha_{h-2}$ (Figure~\ref{fig:walls}). Now the place $e$ is the gap
between the particles $e+2$ and $e+3$, and every gap is narrower than $120^\circ$. The three walls of an $X$ stand
$120^\circ$ apart and turn together with $X$. The stretch of a gap consists of this gap and the two beside it. If these three
are $w$ degrees wide together, then
\[
D_g=\Bigl\lfloor\frac{360-w}{120}\Bigr\rfloor .
\]
So the pair fits exactly if $w>240$. By Proposition~\ref{prop:rings} six particles can stand anywhere on the circle, as long as
every gap is narrower than $120^\circ$.

In the flag \eqref{eq:example} every stretch is $180^\circ$ wide, so the pair is one step behind every gap. For the gap $(3,4)$ take
$\frac58$ of column 4 from column 3. Now the pair fits, for example with the last two columns of
\[
\begin{pmatrix}0&-1&-2&-2&-2&-1&0&0\\2&2&1&0&-1&-\frac34&0&0\\0&1&0&-1&0&1&5&9\\-1&0&1&0&-1&-\frac58&1&2\end{pmatrix} .
\]
Its columns belong to the labels $4,5,6$, then to $1,2,3$ with the factor $-1$, and then to the pair. All $70$ minors are positive.

\section{More particles}\label{sec:more}

\lead{Counting turns} Every place is outside for $n-k+1$ gaps. So
\begin{equation}\label{eq:count}
\sum_gU_g=(k-1)(n-k+1)\,\pi .
\end{equation}
If this is at most $2n\pi$, then some $U_g$ is less than $2\pi$, or all $U_g$ are equal to $2\pi$. In the first case $D_g\le1$ by
Theorem~\ref{thm:steps}. The flags of the second case are limits of flags of the first: a small bridge at the gap $g$ turns the
arrow $\alpha_g$ and no other, so it changes $U_g$ but not the sum. The sum is at most $2n\pi$ for $k=4$, $n\le9$, for $k=5$, $n\le8$, for $k=6$,
$n=8$ and for $k=7$, $n=9$. In these cases one step is enough, and nothing else is needed.

\lead{Nine lights} Let $n=k+2$. Then $Z$ is invertible, so every image comes from only one flag. Three places are outside of each
gap. Put three lights at every gap, one for each of these places. For a generic $X$ a light is on if its place is not a wall
(Figure~\ref{fig:lights}). A place is outside for three gaps, so each of the $k-1$ walls puts out three lights. \textbf{So with $k+2$
visible particles $3(k+2)-3(k-1)=9$ lights stay on, for every $k$ and every generic $X$.} If two of them are at the same gap, at most one
wall is outside, and one step is enough there. For $k\le6$ there are at most eight gaps, so this always happens. For $k=7$ there are nine. If one
step is enough at none of them, two lights never meet, so every gap keeps exactly one light for every $X$. Then all $U_g$ are at least $2\pi$, so by
\eqref{eq:count} they are equal to $2\pi$, and this is the second case above. For $k\ge8$ there are more gaps than lights, and the lights
can stay apart. This happens for the symmetric flag and for all flags near it, because there all $U_g$ are more than $2\pi$ by
\eqref{eq:symU}. So near its image the pair is two steps behind every gap. It never sits deeper here, because $D_g\le n-k=2$.

\begin{figure}[ht]
\centering
\includegraphics[width=.93\linewidth]{lights.pdf}
\caption{The symmetric flag for $k=6$ and for $k=8$, drawn like Figure~\ref{fig:walls}: the whole turn is scaled to $360^\circ$, and the
particle $h$ stands in the direction of $\alpha_{h-k/2}$. The places outside of a gap are then the three gaps opposite to it, shaded here for
the gap on top. A wall puts out one light at each of the three gaps opposite to it. Left: nine lights at eight gaps, so two of them
meet. Right: nine lights at ten gaps. For this flag they stay apart wherever the walls stand.}\label{fig:lights}
\end{figure}

\lead{Other flags with the same image} With more particles $D_g$ can be large for all $g$. But then the image belongs to many
flags, and one good flag is enough. The recursion for loops \cite{ABCCT,T} helps to find it. Up to lower dimension every image is that of
a flag that is put together from smaller pieces, and the pair lies in one of them. This piece may be exchanged for any other one
with the same image. So an induction can work with statements about smaller flags. Appendix~\ref{app:rec} shows in this way that two
steps are always enough, and Appendix~\ref{app:one} that one step is enough for $k\le7$ and for $k=8$, $n\ge11$.

\lead{The image has arrows too} Sometimes no other flag helps, and the image shows it. Go through the functions of
Lemma~\ref{lem:test} in the order
\begin{equation}\label{eq:path}
F_{g,g+n-2},\ \dots,\ F_{g,g+2},\ F_{g,g+1},\ F_{g+1,g+2},\ F_{g+1,g+3},\ \dots,\ F_{g+1,g+n-1}
\end{equation}
and draw them as arrows, like $\alpha_e$. For a positive flag none of them is zero, and two neighbors in this order never point in
opposite directions (Lemma~\ref{lem:path}). So one can follow the angle along the sequence. Let the \emph{range} $W_g$ be the difference between
the largest and the smallest angle on the way. It depends on the coordinates in $\ell$, but whether it is more than $\pi$ or more than
$2\pi$ does not: new coordinates change the angles by a monotone function that commutes with half turns. If the pair fits into the gap $g$, all these arrows lie in one half plane, and $W_g<\pi$. One step allows at most one half turn
more:

\begin{theorem}[The image asks for two steps]\label{thm:range}
If $W_g>2\pi$ for a positive flag, then every positive flag with the same image has $D_g\ge2$.
\end{theorem}

For $n=k+2$ this says nothing new, because then $W_g=U_g$. The range is continuous. So if $W_g>2\pi$ at every gap for one flag and
one $Z$, the same holds for all $Z$ nearby and for an open set of images. Appendix~\ref{app:two} has the proof of the theorem and an example with
$k=9$ and twelve particles, and it gets from there to all $k\ge9$ and $n\ge k+3$. This completes Theorem~\ref{thm:deep}, up to the
appendices.

\section{Remarks}\label{sec:remarks}

\lead{Not decided} For $k\ge9$ and $n\ge k+3$ the need for two steps is shown for an open set of $Z$. It may hold for every positive $Z$. We also
do not know whether the range decides everything, that is, whether an image with $W_g\le2\pi$ always comes from a flag with at most one step behind
the gap $g$, up to lower dimension.

\lead{Checks} Programs that accompany this paper test the statements in exact rational arithmetic on random examples. One of them takes
the pair to a gap bridge by bridge and builds the flag again, for about a thousand gaps with $k$ up to $8$. The number of bridges at the gap
was always the one in Theorem~\ref{thm:steps}. Another program looks at the six points from the vertices of $W$. It found an open side for all
$60$ hexagons, a third of them close to the regular one, and after the moves of Appendix~\ref{app:six} also for $50$ polygons with seven to
nine corners. The flag \eqref{eq:example}, the nine lights, the blocked gaps for up to ten particles, rings as in Proposition~\ref{prop:rings} and the lemmas
of the last three appendices are tested too. The cases for $k=7$ and $k=8$ are worked out in whole numbers, and the list for $k=8$ and eleven
particles is printed. For the example with $k=9$ all minors and all ranges are computed, also after particles have been added to it. Only the angles in the test
of Proposition~\ref{prop:rings} and the printed size of a range are in floating point.

\appendix
\section{\texorpdfstring{$k=3$}{k=3} with more than six particles}\label{app:six}

Let $k=3$ and $n\ge7$. We show \eqref{eq:goal} for every nonnegative flag with at least six nonzero columns. If a point is at
infinity, rule (b) is enough. So let all points be finite. In this appendix a \emph{point} is a point of the plane that is $p_j$ for at
least one nonzero column.

\lead{At most six points} Suppose that there are at most six different points. Divide the labels into six blocks of neighbors
on the ring so that $C_j=c_jD_b$ for all $j$ in the block $b$, with $c_j\ge0$ and not all $c_j$ of a block zero. The six vectors
$\sum_{j\in b}c_jz_j$ form a positive matrix by Cauchy--Binet, and under this matrix the flag with the columns $D_b$ has the same image
as our flag under $Z$. By the case $n=6$ some flag with the columns $D'_b$ and with this image is open at some gap. Then the flag with the
columns $c_jD'_b$ has the same image as ours and is open at the corresponding gap.

\lead{Moves} Now let there be $d\ge7$ different points. Let $c$ of them be corners of the polygon and $f=d-c$ flat. Let $Q$ be the
matrix with the columns $Q_a=(1,\text{corner }a)$. Every column $C_j$ is a nonnegative combination of the two corners next to it, so
$(C_j)=QM$ with a nonnegative $c\times n$ matrix $M$. Put $h_a=\sum_jM_{aj}z_j$. We look for a relation $\kappa\ne0$,
$\sum_j\kappa_jz_j=0$, and a vector $\varphi\ne0$ such that the matrices $C(t)=(C_j+t\kappa_j\varphi)$ keep the pattern for small $t$: which
labels share a point, which points are corners, and which flat point lies on which side. All $C(t)$ have the same image.
\begin{itemize}
\item $c\ge6$. The vectors $h_a\in\R^5$ satisfy $\sum_a\varepsilon_ah_a=0$ for some $\varepsilon\ne0$. Take $\kappa=\varepsilon M$ and any
$\varphi$. Then $C(t)=(Q+t\,\varphi\otimes\varepsilon)M$. The corners move, and the flat points follow.
\item $c\le5$. Now the $h_a$ are independent. For $\varepsilon M$ has at most as many sign changes around the ring as $\varepsilon$, so at most
four, and a nonzero relation between the $z_j$ has at least five sign changes \cite{K}.
\item $c=5$. Take a flat point $p$. Let $\omega_j=r_j$ for its labels and $\omega_j=0$ for the others. Then $\sum_j\omega_jz_j=\sum_a\varepsilon_ah_a$ for
some $\varepsilon$. Take $\kappa=\varepsilon M-\omega$ and $\varphi=(1,p)$. The point $p$ stays, each corner moves on its line through $p$, and the
side with $p$ stays on its line.
\item $c=3$ or $4$. The labels of a corner use one row of $M$, and those of a flat point use two. Counted by points, that makes $c+2f$ uses, at
least $11$ for $c=3$ and at least $10$ for $c=4$. So some row $a$ is used by at least four points for $c=3$, and by at least three points for $c=4$. Let
$\delta$ be a row that is zero at all other points and proportional to $r$ on the labels of each of these points. The condition that
$\sum_j\delta_jz_j$ lies in the span of the $h_b$ consists of $5-c$ linear equations. So its solutions have dimension at least two. One solution is the row
$a$ of $M$. Take a $\delta$ that is not a multiple of it, with $\sum_j\delta_jz_j=\sum_b\varepsilon_bh_b$, and put $\kappa=\delta-\varepsilon M$ and
$\varphi=Q_a$. Then
\[
C(t)=(Q-t\,Q_a\otimes\varepsilon)\,(M+t'e_a\otimes\delta),\qquad t'=t/(1-t\varepsilon_a) .
\]
The corners move on their lines through the corner $a$, and the second factor has its nonzero entries where $M$ has them.
\end{itemize}
In each case $\kappa\ne0$. At a label $j$ of the corner $b$ the row $\varepsilon M$ is $\varepsilon_br_j$. So $\kappa=0$ would give $\varepsilon=0$ in
the first case, $\varepsilon=0$ and $\omega=0$ in the third, and a multiple of the row $a$ for $\delta$ in the last.

\lead{The end of a move} The weights and minors of $C(t)$ are affine in $t$. Those that vanish for small $t$ vanish always. The $t$ for which they are all
nonnegative form a bounded interval, by the argument for $W$ in Section~\ref{sec:eye}. At its end something new vanishes. Labels that share a point
stay together, because $\kappa_j/r_j$ is constant on them. So either a point has gone to infinity, and rule (b) finishes the proof, or there are fewer
different points, or there are as many points but fewer corners. The columns that become zero are multiples of $\varphi$, so they belong to one point,
and columns of at least six other points stay nonzero. After finitely many moves a point is at infinity, or at most six different points are left,
with at least six nonzero columns. (Several points can merge at once, so fewer than six may be left. The blocks above allow this.)
\hfill$\square$

\section{Two steps are always enough}\label{app:rec}

In the last three appendices an \emph{image} is a point of the one-loop amplituhedron. Let $\mathcal D^\nu_g$ be the closure of the set of positive
flags with $D_g\le\nu$. The nonnegative flags form a compact set, so the images of the flags in $\mathcal D^\nu_g$ form a closed set. Finitely many
such sets contain every image as soon as they contain a dense set of images. Then the positive flags with $D_g\le\nu$ for one of these gaps reach
everything up to lower dimension, because all sets are semialgebraic. We may rotate the ring of labels, with the signs of Section~\ref{sec:hiding}, and we may
reverse it. This keeps everything positive, because the signs are the same in the dimensions $k-2$, $k$ and $k+2$.

\lead{A pair inside a label} We say that the pair \emph{fits into the label} $e$ of a positive flag if the arrow makes less than a half turn over the $n-k$ places
$e,\dots,e+n-k-1$. In words: forget the particle $e$. Its two gaps become one, and the pair fits into this gap. Let $\mathcal O_e$ be the closure of
the set of these flags. As in Section~\ref{sec:eye} we call its elements \emph{open}, now at the label $e$.

\begin{lemma}[The pair inside a label]\label{lem:inside}
\begin{enumerate}
\item If the pair fits into the label $e$, both gaps next to $e$ have $D\le1$, and the next gap on each side has $D\le2$.
\item Let $M$ be a nonnegative space of dimension $k$ on labels in the order $e+1,\dots,e+n-1,e',A,B,e''$. Let $C_{e+n}$ be the sum of the columns $e'$
and $e''$, let $P$ be the row space of $C_{e+1},\dots,C_{e+n}$, and let $R$ come from the rows that vanish at $A$ and $B$. If $R\subset P$ is a positive flag, the
pair fits into the label $e$. If $R$ and $P$ only have the right dimensions, the flag lies in $\mathcal O_e$.
\item Every positive flag in which the pair fits into the label $e$ arises from such an $M$.
\end{enumerate}
\end{lemma}

\begin{proof}
(i) Outside of the two gaps next to $e$ are the places above and one more. For the next gaps there are at most two more. The arrow turns by less
than a half turn at each of them.

(ii) Let the flag be positive. Because $R$ has the dimension $k-2$, the columns $A$ and $B$ are a basis of $\ell$. For increasing labels $I$ among $e+1,\dots,e+n-1$ the minors
$(I\,A)$ and $(I\,B)$ are not negative. So the arrows $\alpha_e,\dots,\alpha_{e+n-k}$, written by their values at $A$ and $B$, lie in one closed quarter plane. They
turn to one side in steps of less than $\pi$, so by at most a right angle in all, and in other coordinates by less than $\pi$. If only the dimensions are right, multiply the columns
of $M$, in their order, by a totally positive matrix close to the identity. Then $M$ is positive, and so is the flag: its minors with the label $e+n$ are
$\Delta_{Ke'}+\Delta_{Ke''}$ and $\Delta_{Le'AB}+\Delta_{LABe''}$, where $\Delta$ stands for the minors of $M$.

(iii) For $k=2$ the pair fits into the gap $e$. Then take $e'=C_{e+n}$ and $e''=0$. Let $k\ge3$, and take a generic $X$ without a wall at the places $e,\dots,e+n-k-1$. Its $k-1$ walls lie at the
$k$ places $e-k,\dots,e-1$. So exactly one of these is free, say $f$. If $f=e-k$, all walls are in the stretch of the gap $e$, the pair fits into this gap, and again we
take $e'=C_{e+n}$, $e''=0$. If $f>e-k$, first undo bridges as in the mirror image of Lemma~\ref{lem:bridge}: $C_i$ loses a multiple of $C_{i+1}$, for $i=f+k-1,f+k-2,\dots,e$ in this
order. Each of them moves a wall from $i-k$ to $i-k+1$, and this place is free. In the end $e-k$ is free. Take $M$ as before and put the bridges on again in the
opposite order. The first one, $i=e$, adds a multiple of $C_{e+1}$ to $C_e$, and so a multiple of $(-1)^{k-1}C_{e+1}$ to $C_{e+n}$. Add it to $e''$ instead. For $M$ this is a bridge
from the first column to the last one, with the sign of the ring. The other bridges join neighbors in $M$ and leave $e'$ and $e''$ alone, because $e+1\le i$ and $i+1\le e+n-1$. So $M$ stays
nonnegative.
\end{proof}

\lead{Edges} A bridge at the gap $g$ is an edge that closes this gap in front of the pair. If we cut the edge into two ends $x$ and $y$, the pair can leave through
the opening. Joining the two ends again costs one step:

\begin{lemma}[Joining costs at most one step]\label{lem:join}
Let $R_1\subset P_1$ be a positive flag of dimensions $k-1$ and $k+1$ on the labels $1,\dots,n,x,y$. Let $P$ consist of the $f\in P_1$ with $f(x)+f(y)=0$ and $R$ of those in
$R_1$, both restricted to $1,\dots,n$. Then $R\subset P$ is a positive flag. If a generic $X\in\ell$ has $\mu$ walls outside of the gap between $x$ and $y$ for the first flag, it has at most
$\mu+1$ walls outside of the gap between $n$ and $1$ for the second one.
\end{lemma}

\begin{proof}
All brackets belong to the first flag. Up to common signs the minors of $P$ are $(I\,x)+(I\,y)$, and those of $R$ are $(J\,x\,\sigma\tau)+(J\,y\,\sigma\tau)$. So they are positive, and the plane
$\ell$ is the same for both flags. Let $\omega_e$ be the angles of the arrows $\alpha^1_e$ of the first flag, with $0<\omega_{e+1}-\omega_e<\pi$. Write $n+1,n+2$ for $x,y$. For
$0\le j\le n-k+1$ let $I_j=\{j+1,\dots,j+k-1\}$ and $v_p(X)=(I_j\,p\,X)$ with $p=j+k,\dots,j+n+2$. For $p<q$
\[
v_p(\sigma)\,v_q(\tau)-v_p(\tau)\,v_q(\sigma)=(I_j\,p\,q)\,(I_j\,\sigma\tau)>0 .
\]
So these arrows follow each other to one side within less than a half turn. The first one is $\alpha^1_j$. The last one is $-\alpha^1_{j-1}$, because the column $j+n+2$ is
$(-1)^k$ times the column $j$. So their angles go from $\omega_j$ to $\omega_{j-1}+\pi$.

Outside of the gap between $n$ and $1$ the arrows of the second flag are $v_x+v_y$ for $j=0,\dots,n-k+1$, up to one common sign. So they have angles $\psi_j$ with
$\omega_j<\psi_j<\omega_{j-1}+\pi$. Then $\psi_{j+1}-\psi_j$ lies between $-\pi$ and $\pi$, and by Lemma~\ref{lem:turn} it is the turn at the place $j$. All these $\psi_j$ lie
between $\omega_{-1}$ and $\omega_{n-k+1}+\pi$, while the first flag turns from $\omega_{-1}$ to $\omega_{n-k+1}$ outside of the gap between $x$ and $y$. The walls of $X$ are the places
where the angle passes certain values with the distance $\pi$. The longer interval contains one more of them.
\end{proof}

\begin{lemma}[A step is an edge]\label{lem:edge}
Let $V$ be a nonnegative space of dimension $k+\nu$ on labels in the order $g+1,\dots,g+n,x_1,\dots,x_\nu,A,B,y_\nu,\dots,y_1$. Let $P$ consist of the $f\in V$ with
$f(x_i)+(-1)^{\nu-i}f(y_i)=0$ for all $i$, and $R$ of those with also $f(A)=f(B)=0$. Restrict both to the first $n$ labels. If $R$ and $P$ have the dimensions
$k-2$ and $k$ before and after this, the flag lies in $\mathcal D^\nu_g$, and if it is positive, $D_g\le\nu$. Every positive flag with $D_g\le\nu$ arises in this way.
\end{lemma}

\begin{proof}
First let $V$ be positive. Before anything is joined, the pair is hidden in the gap between $x_\nu$ and $y_\nu$, and no wall of $X=aA+bB$ with $a,b>0$ is outside. Join $x_\nu$ with $y_\nu$,
then $x_{\nu-1}$ with $y_{\nu-1}$, and so on. For Lemma~\ref{lem:join} the columns behind the joined ones move to the front, with the sign of the ring, and back again afterwards. In between
the dimension goes down by one, and with it this sign changes. So these columns change their sign, and this gives the signs in the lemma. By Lemma~\ref{lem:join} at most $\nu$ walls of a generic $X$ of this kind are outside of the gap $g$ in the end. So $D_g\le\nu$, by the first lines of the proof
of Theorem~\ref{thm:steps}.

If $V$ is only nonnegative, multiply its columns, in their order, by a totally positive matrix close to the identity. The new $V$ is positive. Because the dimensions are right, the conditions on $f$ are
independent, and the new flag is close to the old one. If the old flag is positive, a generic $X$ has the same walls for both, and again $D_g\le\nu$. In any case the old flag is a limit of positive flags with $D_g\le\nu$.

For the converse start with the pair in the gap $g$ and the positive matrix with the columns $C_{g+1},\dots,C_{g+n},A,B$. This is a $V$ with $\nu=0$. Let a flag come from a $V$ of dimension $m$, and let a bridge
at the gap $g$ add $sC_g$ to $C_{g+1}$. The new flag comes from this space: put a label $x$ behind $g+n$ and a label $y$ at the end. The old rows have $s$ times the column $g+n$ at $x$ and $0$ at
$y$. One more row has $1$ at $y$, $(-1)^m$ at $g+1$ and zeros elsewhere. The condition for $x$ and $y$ says how much of it is added to an old row, so the dimensions stay right. The other kind of bridge is the mirror image. Bridges at other gaps act on $V$. If there are fewer than $\nu$ bridges at $g$,
add some with $s=0$.
\end{proof}

\lead{The recursion} By Tessler \cite[Theorem~8.2]{T} the images of the closures of certain cells cover the one-loop amplituhedron, for every positive $Z$.
(His $n$ is ours and his $k$ is $k-2$.) So it is enough to look at the images of points of these cells. Choose any label $t$ as the last one, the \emph{center}, and one of the two directions, and
call the other labels $1,2,\dots,c,d$ in this direction. The last step in the construction of a point is one of the following three
\cite[Definition~2.9]{T}. For the first and the last we can take positive matrices as input, because the cells are limits of what comes out.

\emph{Forward limit.} One starts with a nonnegative space of dimension $k$ on the labels $1,\dots,d,l,A,B,t$. The pair sits in the gap between $l$ and $t$. Then the column $l$ is added to the
column $t$, and $l$ is removed \cite[Definition~2.5]{T}. This is Lemma~\ref{lem:inside}(ii) with the halves $l$ and $t$. \textbf{So the flag lies in $\mathcal O_t$: the recursion
itself hides the pair inside a label.}

\emph{Zero column.} A zero column is inserted at $d$.

\emph{Product.} One factor has the labels $1,\dots,a,b,t$ and the other $b,\dots,c,d,t$, with $b=a+1<c$. First come three \emph{shifts}: in the first factor $\frac\alpha\beta$ times the column $b$ is
added to the column $a$, and in the second one $\frac\delta\varepsilon$ times $t$ to $d$ and then $\frac\gamma\delta$ times $d$ to $c$. Then the factors are put together with an additional row, which has the
entries $\alpha,\beta,(-1)^r\gamma,(-1)^r\delta,(-1)^r\varepsilon$ at $a,b,c,d,t$ and zeros elsewhere. Here $r$ is the number of rows of the second factor, and the column $t$ of the first factor gets the sign
$(-1)^{r+1}$ \cite[Definition~2.2]{T}. One factor contains the pair. We call it the loop factor. If $k_1$ is the dimension of its $P$, then $2\le k_1\le k-1$, and it has at least $k_1+2$
labels. The other factor has rank $k-1-k_1$. If this is not zero, it has at least four labels more than its rank.\footnote{A tree cell of rank $r\ge1$ has at least $r+4$ labels, by induction, because in a
product the two numbers of labels add up to the number of all labels plus $2$. If it has exactly $r+4$, the left factor is always the trivial one, of rank zero on the labels $1,2,t$, so in the end there is a product of rank one
on the last five labels. A forward limit with $k_1+1$ labels would start from such a cell of rank $k_1-1$, and these last five labels would be $c,d,A,B,t$. This is excluded in \cite[Definition~2.9]{T}. Products and zero columns
keep the bound.}

\lead{What a step keeps} We need three facts.

(1) \emph{Gaps.} Let the loop factor lie in $\mathcal D^\nu_g$ for one of its gaps between $t,1$, between $1,2$, \dots, between $a-1,a$ if it is the first factor, or between $b,b+1$, \dots, between $c-1,c$ if it is the
second one. Then the product lies in $\mathcal D^\nu_g$. Because this set is closed, we may assume that the loop factor is positive with $D_g\le\nu$. The shifts are bridges at other gaps, and the additional row and the other factor are zero at
all $x_i,A,B,y_i$. So one can form the product with the space $V$ of Lemma~\ref{lem:edge}. (For the gap between $t$ and $1$ put the new labels in front of $1$, with the sign of the ring.) It is nonnegative, joining does not interfere, and the dimensions stay right. (Each joining changes the sign of everything behind the pair. The signs in the product need this change when
the number of rows of the loop factor goes down by one.) The gaps that are lost are those between $a,b$ and $b,t$ for the first factor and those between $c,d$, between $d,t$ and between $t,b$ for the second one.

(2) \emph{Exchange.} Keep the other factor and the additional row, and work modulo their image. Then the image of the product depends only on the image of the loop factor under certain vectors, one for each of its
labels. These vectors are positive if the other factor is positive, and this may be assumed. To see it, put a coordinate space of dimension $k_1+2$ in the place of the loop factor. The product is still
nonnegative, and it has full rank: look only at the labels that the loop factor does not have. If these are $1,\dots,a$, the additional row is zero there except at $a$,
and the other factor has full rank on $1,\dots,a-1$. If they are $b+1,\dots,c,d$, the additional row is zero there except at $c$ and $d$. Undoing the shift from $d$ to $c$
leaves only $d$, and the other factor has full rank on $b+1,\dots,c$. In both cases there are enough labels, by the count above. So by Cauchy--Binet the image of the product has a
positive determinant, and this is the minor of the vectors, with one orientation for all minors. So the loop factor may be replaced by any flag with the same image under these vectors. If the new flag is only a limit of
positive flags, form the products with these and pass to the limit in the images. This is why the statements below are made for every positive $Z$: then they can be used for a loop factor.

(3) \emph{Zero columns.} A zero column can be inserted into the $V$ of Lemma~\ref{lem:edge}. If the new label divides the gap $g$, this works for both parts. In the same way a zero column can be inserted into the $M$ of Lemma~\ref{lem:inside}.

\begin{theorem}\label{thm:two}
Let $k\ge2$, $n\ge k+2$, and let $Z$ be positive. Every image is that of a flag in some $\mathcal D^2_g$. Here one can leave out any three neighboring gaps.
\end{theorem}

\begin{proof}
If $n=k+2$ or $k\le4$, always $D_g\le2$ by Theorem~\ref{thm:steps}. Let $k\ge5$ and $n\ge k+3$, and use induction on $n$ for all $k$ together. Choose the center $t$ so that the gaps between $c,d$, between $d,t$ and between $t,1$
are left out.
\begin{itemize}
\item \emph{Forward limit.} The flag lies in $\mathcal O_t$. By Lemma~\ref{lem:inside}(i) the gap between $1$ and $2$ has at most two steps.
\item \emph{Zero column.} Take $d$ away. On the smaller ring leave out the gaps between $c,t$, between $t,1$ and between $1,2$. By induction another gap has at most two steps. Insert the zero column again.
\item \emph{Product, the first factor is the loop factor.} For this factor leave out the gaps between $a,b$, between $b,t$ and between $t,1$. By induction and (2) another one of its gaps has at most two steps, and by (1) the product keeps
it.
\item \emph{Product, the second factor is the loop factor.} For this factor leave out the gaps between $c,d$, between $d,t$ and between $t,b$. Again the product keeps the gap that is found.\qedhere
\end{itemize}
\end{proof}

\noindent This is Theorem~\ref{thm:deep}(i).

\section{When one step is enough}\label{app:one}

We show Theorem~\ref{thm:deep}(ii): for $4\le k\le7$ and $n\ge k+2$ and for $k=8$, $n\ge11$ every image is that of a flag in some $\mathcal D^1_g$. Fix a positive $Z$ and an image. Say that
the gap $g$ \emph{is near} if the image is that of a flag in $\mathcal D^1_g$, and that the label $e$ \emph{can be opened} if it is that of a flag in $\mathcal O_e$. Then both gaps next to $e$ are
near, by Lemma~\ref{lem:inside}. From now on $(j,j')$ stands for the gap between the neighbors $j$ and $j'$. The next table says what one learns about the whole flag from the smaller case in the last step of the
recursion.

\begin{center}\small
\begin{tabular}{@{}p{.21\linewidth}p{.27\linewidth}p{.45\linewidth}@{}}\toprule
last step & labels that can be opened & gaps that are near\\\midrule
forward limit & $t$ & both next to $t$\\\addlinespace
zero column at $d$ & those of the smaller ring & those of the smaller ring, and for $(c,t)$ both $(c,d)$ and $(d,t)$\\\addlinespace
\raggedright first factor is the loop factor & \raggedright those of the factor except $b$ & those of the factor except $(a,b),(b,t)$\\\addlinespace
\raggedright second factor is the loop factor & \raggedright those of the factor except $d,t$ & those of the factor except $(c,d),(d,t),(t,b)$; and $(d,t)$, if $d$ can be opened in the factor\\\addlinespace
the center alone & those of the core except $d,1$ & those of the core except $(c,d),(d,1),(1,2)$; and $(d,t)$ or $(t,1)$, if $d$ or $1$ can be opened in the core\\\bottomrule
\end{tabular}
\end{center}

\noindent The first two rows are clear from Lemma~\ref{lem:inside} and fact (3). For the products we need two lemmas. The last row is explained after them.

\begin{lemma}\label{lem:keep}
If the loop factor is open at a label, the product is open there too, except for $b$ in a first factor and for $d,t$ in a second one.
\end{lemma}

\begin{proof}
Split the label $e$ into $e',A,B,e''$ as in Lemma~\ref{lem:inside}, and form the product with this $M$. If $e$ is not one of the labels $a,b,c,d,t$, nothing touches it. Otherwise one of the two halves takes over the part of
$e$ in the product: $a''$ for $a$ and $t'$ for $t$ in a first factor, $b'$ for $b$ and $c''$ for $c$ in a second one. This is the half next to the labels that it has to do with. For $t$ in a first factor the columns
$A,B,t''$ then stand in front of the label $1$, with the sign of the ring. So this is again a product of nonnegative matrices, and adding the two halves gives the old product. By Lemma~\ref{lem:inside} it is open at $e$. The exceptions
would need both halves. For example the column $b$ of a first factor is added to $a$.
\end{proof}

\begin{lemma}\label{lem:next}
If the second factor is the loop factor and is open at $d$, the product lies in $\mathcal D^1_g$ for the gap $g=(d,t)$.
\end{lemma}

\begin{proof}
Let $r$ be the dimension of the loop factor and $s=(-1)^r$. By Lemma~\ref{lem:inside} it comes from a nonnegative matrix $m$ on the labels $b,\dots,c,d',A,B,d'',t$. Write $d$ and $y$ for $d'$ and $d''$, and put a new
label $x$ behind $d$ with a $1$ in a new row. This changes the sign of all entries of $m$ behind $x$. Then add the column $x$ to $d$, and $\frac\gamma\delta$ times $d$ to $c$. Now form the product with the other factor $O$,
where $y$ takes the part of $d$ and $B$ that of $c$, with the entry $0$ in the additional row. All these steps keep the matrix nonnegative. The result is a space $V$ on the labels $\dots,d,x,A,B,y,t$:
\begin{center}\small
\setlength{\tabcolsep}{4.4pt}\renewcommand{\arraystretch}{1.3}
\begin{tabular}{@{}lccccccccc@{}}\toprule
& $a$ & $b$ & $c$ & $d$ & $x$ & $A$ & $B$ & $y$ & $t$\\\midrule
rows of $m$ & $0$ & $m_b$ & $m_c+\frac\gamma\delta m_{d'}$ & $m_{d'}$ & $0$ & $-m_A$ & $-m_B$ & $-m_{d''}-\frac\delta\varepsilon m_t$ & $-m_t$\\
new row & $0$ & $0$ & $\frac\gamma\delta$ & $1$ & $1$ & $0$ & $0$ & $0$ & $0$\\
additional row & $\alpha$ & $\beta$ & $0$ & $0$ & $0$ & $0$ & $0$ & $-s\delta$ & $-s\varepsilon$\\
rows of $O$ & $O_a+\frac\alpha\beta O_b$ & $O_b$ & $0$ & $0$ & $0$ & $0$ & $0$ & $0$ & $sO_t$\\\bottomrule
\end{tabular}
\end{center}
The other columns do not change. Now join $x$ and $y$: add to every row the multiple of the new row that makes $f(x)+f(y)=0$, and change the sign of the column $t$ behind the pair. With $m_d=m_{d'}+m_{d''}$ this gives
\begin{center}\small
\renewcommand{\arraystretch}{1.3}
\begin{tabular}{@{}lccccc@{}}\toprule
& $a$ & $b$ & $c$ & $d$ & $t$\\\midrule
rows of $m$ & $0$ & $m_b$ & $m_c+\frac\gamma\delta\bigl(m_d+\frac\delta\varepsilon m_t\bigr)$ & $m_d+\frac\delta\varepsilon m_t$ & $m_t$\\
additional row & $\alpha$ & $\beta$ & $s\gamma$ & $s\delta$ & $s\varepsilon$\\
rows of $O$ & $O_a+\frac\alpha\beta O_b$ & $O_b$ & $0$ & $0$ & $-sO_t$\\\bottomrule
\end{tabular}
\end{center}
This is the product of the loop factor with $O$. By Lemma~\ref{lem:edge} with $\nu=1$ it lies in $\mathcal D^1_g$ for the gap between $d$ and $t$.
\end{proof}

\lead{When the other factor has no rows} This happens for $k_1=k-1$. If the first factor is the loop factor, the columns between $b$ and $c$ are zero. If there are none, the columns $c$ and $d$ are parallel neighbors,
because only the additional row is not zero there. If the second factor is the loop factor and $a\ge2$, the column $1$ is zero. There remains the case $a=1$, $b=2$.

\lead{The center alone} In this case the ring of the loop factor consists of all labels except $1$. Subtract multiples of the additional row from the rows $m$ of the loop factor, so that they vanish at $t$. The columns of these rows are then
\[
1:\ (-1)^k\tfrac\alpha\varepsilon m_t,\quad 2:\ m_2+\tfrac\beta\alpha\,(\text{column }1),\quad 3,\dots,c-1:\ m_j,\quad c:\ m_c+\tfrac\gamma\delta m_d,\quad d:\ m_d .
\]
Let the \emph{core} be the loop factor with its label $t$ moved to the front, under the name $1$ and with the column $(-1)^k\frac\alpha\varepsilon m_t$. It is a flag of dimensions $k-3$ and $k-1$ on the ring $1,\dots,c,d$ without $t$. Because $(-1)^k$ is the sign of
this ring, the core is the loop factor up to a positive factor in one column. So by (2) the statements for every positive $Z$ can be used for it. The whole flag comes from the core in this way: insert the label $t$ with a $1$ in a new row of $R$. Then make four bridges: add $\frac\alpha\varepsilon$ times $t$ to $1$, $\frac\beta\alpha$ times $1$ to $2$, $\frac\delta\varepsilon$ times $t$ to $d$, and
$\frac\gamma\delta$ times $d$ to $c$. This is symmetric to both sides of $t$, and it gives the last row of the table. For the bridges are at the gaps $(c,d),(d,t),(t,1),(1,2)$. So for every other gap of the core one can take its $V$ with one more row for
the label $t$. If the core is open at $2$ or $c$, this remains so, because the bridge can go to the half next to $1$ or $d$. If it is open at $d$, Lemma~\ref{lem:next} with an $O$ without rows gives the gap $(d,t)$, and the mirror image gives $(t,1)$ for the
label $1$.

\lead{Zero and parallel columns} If an image comes from a flag with a zero column at $x$, it is an image for $n-1$ particles, with $Z$ without the column $x$. If it comes from a flag whose columns at two neighbors $j,j+1$ are $\lambda u$ and
$\mu u$ with $\lambda,\mu\ge0$ and not both zero, it is an image for $n-1$ particles, with $\lambda z_j+\mu z_{j+1}$ in the place of both columns. The new $Z$ is positive. A gap that is near for $n-1$ is near for $n$: insert the zero column into $V$, or split a
column of $V$. So for such images the case of $k$ and $n-1$ in Theorem~\ref{thm:deep}(ii) gives the case of $k$ and $n$.

\lead{Counting} Let $n=k+2$. Then every image has only one flag. Let the arrow turn by $p_j$ at the place $j$, and let $q_j=1-p_j/\pi$ be the \emph{slack} there. So
\[
0<q_j<1,\qquad\sum_jq_j=(k+2)-(k-1)=3 .
\]
If the gap $g$ is not near, then $q_g+q_{g+1}+q_{g+2}\le1$, because $U_g\ge2\pi$. If the label $e$ cannot be opened, then $q_e+q_{e+1}\le1$. Outside of a set of lower dimension both hold with $<$. Now take several sums of this kind, and perhaps single
places, that together contain every place exactly $w$ times. They add up to $3w$, and each of them is less than $1$. \emph{So this is a contradiction if there are at most $3w$ of them.} For all $k+2$ gaps together $w=3$, and the condition is $k\le7$.

\begin{lemma}\label{lem:small}
For every positive $Z$ and every image the following holds.
\begin{enumerate}[label=\textup{(\alph*)}]
\item $k=2$: every label can be opened.
\item $k=3$, $n\ge5$: at least three labels can be opened.
\item $k=4$, $n\ge6$: at least one label can be opened.
\item $k=4$, $n\ge6$: let $f$ be a label and $h$ a gap that is not next to $f$. Then a label other than $f$ can be opened, or $h$ is near.
\item $k=5$, $n\ge7$: let $f$ be a label and $\mathcal N$ a set of three neighboring gaps that contains both gaps next to $f$. Then a label other than $f$ can be opened, or a gap outside of $\mathcal N$ is near.
\end{enumerate}
\end{lemma}

\begin{proof}
Each time we choose the center $t$ and go through the last steps of the recursion. \emph{First} and \emph{second} say which factor is the loop factor. What a factor or a core keeps can be read off from the table. \emph{Induction}
means the same statement for $n-1$.

(a) The arrow makes only one half turn on the whole ring.

(b) Let $n=5$. If three labels cannot be opened, two of them are not neighbors. Their two pairs of places and the fifth place give three sums that contain every place once, a contradiction. Let $n\ge6$. If some label cannot be opened, make
it the center $t$. A forward limit is then impossible. Zero column: induction. In a product $k_1=2$. First: $t$ can be opened by (a), a contradiction. Second: all labels $b,\dots,c$ can be opened. If these are only two, then $a=n-4\ge2$, the
column $1$ is zero, and we use induction.

(c) Let $n=6$. If no label can be opened, three labels that are not neighbors give three sums that contain every place once. Let $n\ge7$, with any center. Forward limit: $t$. Zero column: induction. $k_1=2$: $t$ if first, $c$ if second.
$k_1=3$: three labels by (b), and at most two of them are lost.

(d) Let $n=6$, and let $h$ not be near. Then the slacks at $h,h+1,h+2$ have a sum less than $1$, and the other three a sum of more than $2$. So any two of these have more than $1$, and the labels $h+3$ and $h+4$ can be opened. One of them is not
$f$. Let $n\ge7$. Choose $d$ and $t$ as the two labels at $h$, in the order for which $c\ne f$. Forward limit: $t$. Zero column: induction for $f$ and the gap $(c,t)$. $k_1=2$: $t$ if first, $c$ if second. $k_1=3$, first: three labels by (b), only $b$ is
lost, and one of the other two is not $f$. $k_1=3$, second: by (b) a label other than $d,t,f$ can be opened in the factor, or exactly these three. In the second case $h=(d,t)$ is near by Lemma~\ref{lem:next}.

(e) Let $n=7$. The gaps outside of $\mathcal N$ are four neighbors $g,\dots,g+3$. If $g$ and $g+3$ are not near, their six places and the seventh one give three sums that contain every place once. Let $n\ge8$. By reflection we may assume that $\mathcal N$ consists
of $(f-2,f-1)$, $(f-1,f)$, $(f,f+1)$. Take $c=f$, $d=f+1$, $t=f+2$. So $1$ is the label $f+3$.
\begin{itemize}
\item Forward limit: $t$. Zero column: induction with the gaps $(f-2,f-1)$, $(f-1,f)$, $(f,f+2)$.
\item $k_1=2$: $t$ if first, $b$ if second, and $b\ne c=f$.
\item $k_1=3$, first: a label other than $b$ by (b), and $f=c$ is not in this factor. Second: a label other than $d,t,f$, or $d$ can be opened in the factor and $(d,t)$ is near.
\item $k_1=4$, first: (d) for the factor with the label $b$ and the gap $(t,1)$. Second with $a\ge2$: the column $1$ is zero, induction.
\item The center alone: the core has dimension $4$ and $n-1\ge7$ gaps. So it has a gap $h$ other than $(f-2,f-1)$, $(f-1,f)$, $(f,f+1)$, $(f+1,f+3)$, $(f+3,f+4)$. Use (d) for the core with $f$ and $h$. If the label is $d$ or $1$, the gap between
it and $t$ is near, and it is not in $\mathcal N$. Any other label stays open, and $h$ stays near.\qedhere
\end{itemize}
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:deep}(ii) for $k\le6$]
For $k=4$ and $k=5$ use (c) and (e) of Lemma~\ref{lem:small}. Let $k=6$. For $n=8$ we have counted. For $n\ge9$ use induction on $n$ with any center.
\begin{itemize}
\item Forward limit: the gaps next to $t$. Zero column: induction.
\item $k_1=2$ or $3$: by (a) or (b) a label can be opened that is not lost.
\item $k_1=4$, first: (d) with the label $b$ and the gap $(t,1)$. Second: (d) with the label $t$ and the gap $(c-1,c)$. If the label that can be opened is $d$, the gap $(d,t)$ is near.
\item $k_1=5$, first: a zero column or parallel columns, induction. Second with $a\ge2$: a zero column, induction.
\item The center alone: the core has dimension $5$ and $n-1\ge8$ labels. Use (e) with $f=d$ and the gaps $(c,d)$, $(d,1)$, $(1,2)$. If the label is $1$, the gap $(t,1)$ is near. Any other label stays open, and any other gap stays near.\qedhere
\end{itemize}
\end{proof}

\lead{\texorpdfstring{$k=7$ and $k=8$}{k=7 and k=8}} The proof is of the same kind but has more cases, and a program has found it. It works with statements of this form, for a ring of labels and three sets of labels and gaps:
\begin{center}
\emph{some label of the first set can be opened, or some gap of the second set is near,\\ or there is an event at labels of the third set.}
\end{center}
An \emph{event} is a zero column at a label of the third set, or parallel columns at two of them that are neighbors on the whole ring. The third set contains the labels at which the columns of the factor or core
are those of the whole flag: after a product the labels $1,\dots,a-1$ of a first factor or $b+1,\dots,c-1$ of a second one, and for the center alone all labels of the core except $c,d,1,2$. So the whole flag has the event too, and if the case
of $k$ and $n-1$ is known, an event settles the question. A zero column or parallel columns that do not settle it lead to a statement for a smaller ring: the zero column is removed, or the two columns are joined into one. As in the
paragraph on zero and parallel columns, the labels and gaps that are found there count for the whole ring. A gap in the place of the removed label stands for both gaps next to this label, and a joined label is left out. If a ring has two labels more than its $k$, the program counts slacks. Otherwise it tries every center and both directions and goes through all last steps with
the table above. It uses only whole numbers.

Finitely many $n$ are enough. The cells have dimension $4(k-1)$ \cite[Theorem~2.1]{T}, and scaling the columns by positive numbers maps every cell to itself, as one sees step by step. A scaling that fixes $P$ acts on the
columns by a linear map. Its factors on $k$ independent columns determine this map, and with it the factor of every other column that is not zero. So the orbit of a flag without zero columns has at least the dimension $n-k$. For $n>5k-4$ this is more than $4(k-1)$. So then every point of a cell has a zero column, and the case of $n$ follows from the case of
$n-1$.

The program derives the case of $k$ and $n$ from the case of $k$ and $n-1$ for $k=4,\dots,7$ with $k+3\le n\le5k-4$ and for $k=8$ with $12\le n\le36$. For $k\le7$ we have counted the case $n=k+2$. For $k=8$ the start is $n=11$.

\lead{\texorpdfstring{$k=8$, $n=11$}{k=8, n=11}} Here the case with one particle less is false, so an event does not help. But only few events are possible for one image. We may take the image of a positive flag. Let $w_j$ be the class of $z_j$ in the plane $\R^{k+2}/Z(P)$. By Cauchy--Binet it turns at every
\emph{edge} $(j,j+1)$ to the same side by an angle $\varphi_j$ between $0$ and $\pi$. On the whole ring it turns by $(k+1)\pi$, as one sees for the symmetric flag and a symmetric $Z$. Let $r_j=1-\varphi_j/\pi$. So $0<r_j<1$, and the sum of all $r_j$ is
$n-k-1=2$.
\begin{itemize}
\item If the image comes from a flag with a zero column at $x$, then $\varphi_{x-1}+\varphi_x\le\pi$ by Cauchy--Binet without the label $x$. So $r_{x-1}+r_x\ge1$.
\item If it comes from a flag with parallel columns at $j$ and $j+1$, then $w_{j-1}$ and $w_{j+2}$ are both at most a half turn away from some vector between $w_j$ and $w_{j+1}$. So $\varphi_{j-1}+\varphi_j+\varphi_{j+1}\le2\pi$, and
$r_{j-1}+r_j+r_{j+1}\ge1$.
\end{itemize}
Two such sums without a common edge would use up the whole sum $2$, and nothing would be left for the other edges. So any two events that are possible for the same image have an edge in common. Their edges are at most three neighbors out of eleven. So
all of them lie among seven neighboring edges, and as for intervals on a line there is an edge that belongs to all of them. Call it $(0,1)$. Then only zero columns at $0$ and $1$ and parallel columns at $10,0$, at $0,1$ and at $1,2$ are possible. In all other cases an event is a contradiction. With this the program finds a proof
that consists of $34$ statements. In $28$ of them it counts slacks, and there the sums contain every place exactly once. The list is printed in the output that accompanies this paper, and one can follow it by hand. This completes the proof of
Theorem~\ref{thm:deep}(ii).

\section{When two steps are needed}\label{app:two}

This appendix treats Theorem~\ref{thm:range} and the second half of Theorem~\ref{thm:deep}(iii). The first half is in Section~\ref{sec:more}.

\lead{Four coordinates} Take a positive flag and a positive $Z$, and let $\bar z_j$ be the image of $z_j$ in $\R^{k+2}/Z(R)\cong\R^4$. Write $\bar z_j=(x_j,w_j)$ with $x_j,w_j\in\R^2$, so that $Z(P)/Z(R)$ is the plane $w=0$. For two vectors
of $\R^2$ let $u\wedge v$ be their determinant. An \emph{edge} is a pair of neighbors $(j,j+1)$. All minors of $R$, $P$ and $Z$ are positive. So by Cauchy--Binet, and with suitable orientations,
\begin{equation}\label{eq:quad}
w_j\wedge w_{j+1}>0,\qquad\det(\bar z_i,\bar z_{i+1},\bar z_j,\bar z_{j+1})>0\ \text{ if these two edges have no label in common.}
\end{equation}
For three labels let
\[
V_{abc}=x_a\,(w_b\wedge w_c)+x_b\,(w_c\wedge w_a)+x_c\,(w_a\wedge w_b) .
\]
In the proof of Lemma~\ref{lem:test} the function $F_{e,b}(X)$ is a determinant. In the four coordinates it is $s\wedge V_{b,b+1,e+n}$, up to a common sign, and $s\in\R^2$ depends on $X$ by an invertible linear map. So the arrows $F_{e,b}$ turn like the vectors
$V_{b,b+1,e+n}$. A direct computation gives
\begin{equation}\label{eq:VV}
V_{abc}\wedge V_{abd}=(w_a\wedge w_b)\,\det(\bar z_a,\bar z_b,\bar z_c,\bar z_d) .
\end{equation}

\lead{Rows} The \emph{row} of the label $e$ consists of the vectors $V_{b,b+1,e}$ for the $n-2$ edges that do not contain $e$, in the order $b=e-n+1,\dots,e-2$. With $B_j=V_{j-1,j,j+1}$ its first vector is $B_{e+1}$ and its last one is $B_{e-1}$. By \eqref{eq:VV} and
\eqref{eq:quad} $B_j\wedge B_{j+1}>0$. So $B$ turns at every edge $(j,j+1)$ to the same side, by an angle $\theta_j$ between $0$ and $\pi$. The sequence \eqref{eq:path} is the row of $g+n$ from its end to its beginning and then the row of $g+n+1$ from its beginning to its
end.

\begin{lemma}\label{lem:path}
No vector of a row is zero, and two neighbors in the sequence \eqref{eq:path} never point in opposite directions.
\end{lemma}

\begin{proof}
Between the two rows the neighbors are $B_{g+n+1}$ and $B_{g+n+2}$. Let $V_{b,b+1,e}$ and $V_{b+1,b+2,e}$ be neighbors in a row, and let $s\ge0$. Then
\[
V_{b,b+1,e}+s\,V_{b+1,b+2,e}=V_{u,b+1,e}\qquad\text{with }\ \bar z_u=\bar z_b-s\,\bar z_{b+2} .
\]
Here $w_u\wedge w_{b+1}=w_b\wedge w_{b+1}+s\,w_{b+1}\wedge w_{b+2}>0$. If the vector $V_{u,b+1,e}$ were zero, $\bar z_e$ would be a combination of $\bar z_u$ and $\bar z_{b+1}$. But
\[
\det(\bar z_u,\bar z_{b+1},\bar z_{e-1},\bar z_e)=\det(\bar z_b,\bar z_{b+1},\bar z_{e-1},\bar z_e)+s\,\det(\bar z_{b+1},\bar z_{b+2},\bar z_{e-1},\bar z_e)>0 .
\]
(For $b+2=e-1$ the last determinant is zero.) The last vector $B_{e-1}$ of the row is not zero either, because $B_{e-1}\wedge B_e>0$.
\end{proof}

So one can follow the angle along a row and along \eqref{eq:path}, in steps of less than a half turn to one side or the other.

\lead{Whole turns} Some of the next statements are clear at first only up to whole turns. But the positive flags together with the positive $Z$ form a connected set, as in the proof of Lemma~\ref{lem:turn}. So a number of whole turns that depends continuously on them is always the same, and one can read
it off in a simple case: for the gap $e$ take a flag with the pair in this gap. Then all vectors in the rows of $e$ and $e+1$ lie in one half plane, by Lemma~\ref{lem:test}. For example, this shows that one can count all angles together: go around the ring with $B_{j+1}$ behind $B_j$ by $\theta_j$, and from there along the rows.

\begin{proof}[Proof of Theorem~\ref{thm:range}]
Let a positive flag have $D_g\le1$. By Lemma~\ref{lem:edge} it comes from a nonnegative $V$ of dimension $k+1$. We call its labels $1,\dots,n,x,A,B,y$. First let $V$ be positive. Then the flag is positive: its minors are
$(K\,x)+(K\,y)$ for $P$ and $(L\,x\,A\,B)+(L\,A\,B\,y)$ for $R$, in brackets of $V$. This remains so if the column $y$ is multiplied by a number $s>0$. Now move the column $y$ to the front, with the sign of the ring, and call it $0$, so $0=(-1)^ky$. Then $V$ is positive in the
order $0,1,\dots,n,x,A,B$. For all sets $J$ of $k-1$ labels among $1,\dots,n$ the bracket $(J\,X)$ of the flag is, up to one common sign, $(J\,x\,X)-(0\,J\,X)$ in brackets of $V$. For $k$ increasing labels $K$ from $0,1,\dots,n,x$ the minors $(K\,A)$ and $(K\,B)$ are positive. So the arrows
$X\mapsto(K\,X)$, written by their values at $A$ and $B$, lie in the open quarter plane of the angles between $0$ and $\frac\pi2$.

By \eqref{eq:F} every arrow in \eqref{eq:path} is a sum $\sum_J\zeta_J\,(J\,X)$ with $\zeta_J\ge0$. So it is $v-u$ with $v=\sum_J\zeta_J\,(J\,x\,X)$ and $u=\sum_J\zeta_J\,(0\,J\,X)$, both in this quarter plane. For $s>0$ also $v-su$ is not zero: it is the same
arrow for $V$ with $s$ times the column $y$. So $u$ and $v$ never have the same direction, and it is always the same one of them that comes first. If $x$ tends to $A$ and $y$ to $B$, then $u$ tends to $(\Delta,0)$ and $v$ to $(0,\Delta)$ with $\Delta=\sum_J\zeta_J\,(J\,A\,B)>0$. So
$u$ comes first. Then $v-u$ has an angle between that of $v$ and that of $u$ plus $\pi$. This lies between $0$ and $\frac32\pi$.

These are the angles that we get by following the sequence. For the difference is a whole number of turns, and in the limit above all arrows are positive multiples of $(-1,1)$. So $W_g<\frac32\pi$ in these coordinates, and $W_g<2\pi$ in all others. If $V$ is only nonnegative, the flag is a limit
of positive flags that come from positive $V$. In fixed coordinates $W_g$ is continuous, so $W_g\le2\pi$.
\end{proof}

\lead{Neighboring rows} Count all angles together as above. Let $\Theta_e(b)$ be the angle of $V_{b,b+1,e}$ in the row of $e$, and $\overline\Theta(e)$ and $\underline\Theta(e)$ the largest and the smallest one in this row. Their difference is the range of the \emph{label} $e$.

\begin{lemma}\label{lem:rows}
For edges $(b,b+1)$ that contain neither $e$ nor $e+1$ we have $0<\Theta_{e+1}(b)-\Theta_e(b)<\pi$. So $\overline\Theta(e)<\overline\Theta(e+1)$, $\underline\Theta(e)<\underline\Theta(e+1)$, and $W_g=\overline\Theta(g+1)-\underline\Theta(g)$.
\end{lemma}

\begin{proof}
By \eqref{eq:VV} $V_{b,b+1,e}\wedge V_{b,b+1,e+1}=(w_b\wedge w_{b+1})\det(\bar z_b,\bar z_{b+1},\bar z_e,\bar z_{e+1})>0$. So the claim is true up to whole turns, and for a flag with the pair in the gap $e$ all these vectors lie in one half plane. In the row of $e$ only the edge
$(e+1,e+2)$ is left, with $B_{e+1}$, and $B_{e+2}$ in the row of $e+1$ has a larger angle. In the row of $e+1$ only the edge $(e-1,e)$ is left, with $B_e$, and $B_{e-1}$ in the row of $e$ has a smaller angle.
\end{proof}

\begin{lemma}[One more particle]\label{lem:crowd}
Suppose that for $k$ and $n$ some image has $W_g>2\pi$ at every gap, and that the range of the label $e$ is more than $2\pi$ too. Then this is also possible for $k$ and $n+1$.
\end{lemma}

\begin{proof}
Insert a new label $x$ between $e$ and $e+1$, with a zero column in the flag and with $z_x=z_e+\mu z_{e+1}$ for a small $\mu>0$. This is a limit of positive flags and positive $Z$. The spaces $Z(R)$ and $Z(P)$ do not change.
\begin{itemize}
\item \emph{Rows of labels $l\ne e,x,e+1$.} Here $V_{e,x,l}=\mu V_{e,e+1,l}$ and $V_{x,e+1,l}=V_{e,e+1,l}$. So the direction at the edge $(e,e+1)$ appears twice, and nothing else changes.
\item \emph{Rows of $e$ and $e+1$.} They get the additional vector $V_{e,x,e+1}=0$. For positive flags near the limit it is not zero. One more vector in a row can only make its range larger. (Between $B_e$ and $B_{e+1}$ there are now two turns. Together they are less than $2\pi$, so they are
$\theta_e$ as before.)
\item \emph{Row of $x$.} It consists of $V_{b,b+1,e}+\mu V_{b,b+1,e+1}$ for the edges that contain neither $e$ nor $e+1$, of $B_{e+1}$ and of $\mu B_e$. By Lemma~\ref{lem:rows}, now for the neighbors $e,x$ and $x,e+1$, the angles are between those in the rows of $e$ and $e+1$. For
small $\mu$ they are as close as we like to those in the row of $e$, except for the last one.
\end{itemize}
So near the limit, for positive flags and positive $Z$, the ranges of the gap $(e,x)$ and of the label $x$ are at least that of the label $e$, the range of the gap $(x,e+1)$ is at least the old $W_e$, and those of the other gaps are at least
as large as before, each up to an arbitrarily small number. This is enough, because the given ranges are more than $2\pi$.
\end{proof}

\begin{lemma}[One more particle and one more dimension]\label{lem:wind}
Suppose that for $k$ and $n$ some image has $W_g>2\pi$ at every gap. Then this is also possible for $k+1$ and $n+1$. If the range of some label is more than $2\pi$, it stays so.
\end{lemma}

\begin{proof}
Insert a label $x$ between $j$ and $j+1$. In the flag and in $Z$ the column $x$ is zero, all columns behind it change their sign, and there is one more row. For the flag this is a row of $R$ with the entries $\lambda,1,\mu>0$ at $j,x,j+1$. For $Z$ it has only a $1$ at $x$. Both
are nonnegative: the flag comes by two bridges from the one with only a $1$ at $x$ in the new row. The new $Z(R)$ is spanned by the old one and by $\lambda z_j-\mu z_{j+1}$ with a $1$ in the new coordinate. So in the quotient of dimension four
\[
\bar z'_x=-\lambda\bar z_j+\mu\bar z_{j+1},\qquad\bar z'_l=\bar z_l\ \ (l\le j),\qquad\bar z'_l=-\bar z_l\ \ (l>j) .
\]
\begin{itemize}
\item \emph{Rows of labels other than $j,x,j+1$.} The direction at the edge $(j,j+1)$ appears twice. All vectors in the rows of the labels behind $x$ change their sign. So these rows move up by $\pi$ against the others, because $V'_{j-1,j,x}=\mu B_j$ and $V'_{x,j+1,j+2}=-\lambda B_{j+1}$.
(The turn from the first to the second of these vectors is less than $2\pi$, so it is $\theta_j+\pi$.)
\item \emph{Rows of $j$ and $j+1$.} They get the additional vector $V'_{j,x,j+1}=0$, which can only make the range larger near the limit. The row of $j+1$ also moves up by $\pi$.
\item \emph{Row of $x$.} For edges that contain neither $j$ nor $j+1$ the vector is $\mu V_{b,b+1,j+1}-\lambda V_{b,b+1,j}$. By Lemma~\ref{lem:rows}, now for the neighbors $j,x$ and $x,j+1$, its angle is between $\Theta_{j+1}(b)$ and $\Theta_j(b)+\pi$. For the edge $(j+1,j+2)$ the vector is
$-\lambda B_{j+1}$, with the angle $\Theta_j(j+1)+\pi$. For the edge $(j-1,j)$ it is $\mu B_j$, with the angle $\Theta_{j+1}(j-1)$. So the largest angle in this row is at least $\overline\Theta(j+1)$, and the smallest one is at most $\underline\Theta(j)+\pi$.
\end{itemize}
So near the limit, for positive flags and positive $Z$, the ranges of the gaps $(j,x)$ and $(x,j+1)$ are at least $\overline\Theta(j+1)-\underline\Theta(j)=W_j$, and all others are at least as large as before, each up to an
arbitrarily small number. This is enough, because the given ranges are more than $2\pi$.
\end{proof}

\lead{An example with \texorpdfstring{$k=9$ and $n=12$}{k=9 and n=12}} The columns belong to the labels $0,\dots,11$.
\begin{center}\small
\setlength{\tabcolsep}{5.6pt}
\begin{tabular}{@{}lrrrrrrrrrrrr@{}}\toprule
$w^1$ & $10$ & $7$ & $20$ & $15$ & $4$ & $2$ & $-3$ & $-7$ & $-13$ & $-5$ & $7$ & $6$\\
$w^2$ & $-2$ & $-5$ & $-19$ & $-20$ & $-9$ & $-6$ & $-8$ & $-10$ & $-11$ & $-3$ & $5$ & $1$\\
$f$ & $-5$ & $-2$ & $-4$ & $-1$ & $1$ & $1$ & $4$ & $6$ & $5$ & $-2$ & $-7$ & $-4$\\
$x^1$ & $8$ & $2$ & $-5$ & $-15$ & $-8$ & $-4$ & $5$ & $10$ & $7$ & $1$ & $-2$ & $3$\\
$x^2$ & $-3$ & $-8$ & $-21$ & $-8$ & $3$ & $3$ & $5$ & $1$ & $-9$ & $-5$ & $6$ & $3$\\\bottomrule
\end{tabular}
\end{center}
All $3\times3$ minors of the first three rows have the same sign, and so have all $5\times5$ minors. Change the sign of every other column. Let $P$ consist of the vectors that are orthogonal to the first three rows, and $R$ of those that are orthogonal to all five. Then $R\subset P$ is a positive flag. Let
$\kappa_j=1$ except for
\[
\kappa_6=\tfrac{3472}5,\qquad\kappa_7=\tfrac{296}5,\qquad\kappa_9=\tfrac{39118}5,\qquad\kappa_{10}=\tfrac{29689}5 .
\]
Then $\sum_j\kappa_j\,(x^1,x^2,w^1,w^2)_j=0$ for the numbers in the table. Let the rows of $Z$ span the space orthogonal to $((-1)^j\kappa_j)_j$. This $Z$ is positive, and up to the sign $(-1)^j$ the columns of the table without $f$ are the $\bar z_j$. From them one can compute all rows. \emph{The range is
more than $2\pi$ at every gap, and also for the label $9$.} In the coordinates of the table the smallest range of a gap is about $2.017\,\pi$, between $6$ and $7$, and that of the label $9$ is about $2.011\,\pi$.

\begin{proof}[End of the proof of Theorem~\ref{thm:deep}(iii)]
From the example Lemma~\ref{lem:wind} leads to $n=k+3$ for all $k\ge9$, with a label whose range is more than $2\pi$. From there Lemma~\ref{lem:crowd} leads to all $n\ge k+3$, because the label $e$ keeps its range. The ranges are continuous. So in each case $W_g>2\pi$ at every gap for all $Z$ in some open
set and for an open set of images, and Theorem~\ref{thm:range} shows that the flags with at most one step miss these images.
\end{proof}

\section*{A note on process}
{\small\noindent
Learned Response Labs is a research collaboration between the author and AI systems. The proofs, text, software and other artifacts of this program were primarily generated by AI coding harnesses (OpenAI Codex and Anthropic Claude Code) operating adversarially: results were reviewed in multi-model audits, each system checking work produced by the other. The author designed and directed the research program.

The random examples illustrate the statements and enter no proof. Two computer calculations do: the list of cases for $k=7$ and $k=8$ in Appendix~\ref{app:one}, and the signs and ranges of the example with $k=9$ in Appendix~\ref{app:two}.

The decision to circulate this paper, and the judgment that the process behind it makes the results worth a referee's time, are the author's. The results are offered as proof candidates pending external review. No priority claim is made.\par}

\vfill
\noindent\begin{minipage}{\linewidth}
\footnotesize\color{dim}\textcopyright\ 2026 Adam Guetz. Text and figures are licensed under
\href{https://creativecommons.org/licenses/by/4.0/}{CC BY 4.0}.
The accompanying original code is licensed under
\href{https://www.apache.org/licenses/LICENSE-2.0}{Apache 2.0}.\end{minipage}
\end{document}